\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Near-Logarithmic Integrality Gaps for Planar Directed Multicut and Doubly-Logarithmic Bounds for Directed Skew Multicut},
  pdfauthor={Qian Peng and Peiwei Wu}
}

\newtheorem{mainresult}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\LP}{\mathrm{LP}}
\newcommand{\IP}{\mathrm{IP}}
\newcommand{\dem}{\mathcal{T}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\loss}{C^*_{k,h}}
\title{Near-Logarithmic Integrality Gaps for Planar Directed Multicut and Doubly-Logarithmic Bounds for Directed Skew Multicut}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
The path LP for edge-weighted directed multicut on \(n\)-vertex planar
digraphs has integrality gap \(O(\log n\,\log\log n)\).
The same bound holds for the Lipschitz constant of random bounded
quasipartitions. Both bounds are within a factor of \(O((\log\log n)^2)\)
of the \(\Omega(\log n/\log\log n)\) lower bound we prove on planar
acyclic digraphs of treewidth three.
For directed skew multicut on arbitrary digraphs we obtain an
\(O(\log\log k)\) gap when source \(i\) must be separated from targets
\(1\) through \(i\), for \(1\le i\le k\).
Both upper bounds use a randomized binary search on ordered sources.
At each pivot two shared thresholds define a range in which the search
can stop immediately. We bound the probability of a label decrease
across an arc by charging threshold crossings to these stops.
On a planar digraph we apply the search in both directions on short
paths covering a balanced separator. For the lower bound we compute
the exact fractional optimum, integral optimum and quasipartition loss
on a recursive family and preserve all three values on full
north-and-east grids with nonuniform lengths.
\end{abstract}

\section{Introduction}

In directed edge multicut each demand specifies an ordered pair of
vertices. We pay for a set of arcs meeting every directed path from
the first vertex to the second in each pair. The path LP assigns
nonnegative lengths to arcs, requires each demand path to have length
at least one and pays for each arc in proportion to its length.
When the fractional optimum is positive, how large can the ratio of
the integral to the fractional optimum be? We state upper bounds as
inequalities, so they also cover zero optimum.
We consider two restrictions, one on the graph and one on the demands.
The same rounding argument applies to both.

\subsection{\texorpdfstring{T\kern0.04em wo}{Two} upper bounds}

Write \(\IP\) and \(\LP\) for the integral and fractional optima.
All prices and lengths are nonnegative. For an integer \(a\ge 1\) define
\begin{equation}\label{eq:levels}
 H_a=\lceil\log_2(a+1)\rceil,\qquad
 L_a=\lceil\log_2(H_a+1)\rceil,\qquad
 M_a=\lceil\log_2(2a+1)\rceil .
\end{equation}
Thus \(H_a\) is the bit length of \(a\), \(L_a=H_{H_a}\) and
\(M_a=H_{2a}\). Unmarked logarithms are natural. Planarity refers
to the underlying undirected graph of the supply digraph.
Let \(C(n)\) be the least uniform loss for
bounded quasipartitions on planar digraphs with \(n\) vertices, over
all lengths and positive scales. In the deletion formulation below,
loss is the multiplier of the normalized arc length in the marginal
bound. Section~\ref{sec:definitions} proves the equivalence with the
usual formulation by transitive relations.

\begin{mainresult}[Planar directed edge multicut and quasipartitions]\label{thm:planar}
Let \(G\) be a planar digraph on \(n\ge 1\) vertices with arc lengths
\(\lambda\), and let \(D>0\). There is a random arc set \(F\) such that
every pair \(x,y\) reachable in this order in \(G-F\) has original
directed distance \(d_{G,\lambda}(x,y)<D\), and
\begin{equation}\label{eq:planar}
 \Pr[e\in F]\le (20M_n+1440H_nL_n)\frac{\lambda(e)}{D}
 \qquad\text{for every arc }e .
\end{equation}
In particular \(C(n)\le 20M_n+1440H_nL_n=O(\log n\,\log\log n)\).
For all ordered demands and arc prices on \(G\),
\(\IP\le (20M_n+1440H_nL_n)\LP\).
\end{mainresult}

Kawarabayashi and Sidiropoulos~\cite[Theorems~I.3--I.4]{KS} obtained
an \(O(\log^2 n)\) planar bound using short directed paths.
We follow the layering and separator framework of Thorup~\cite{Thorup}
and the planar separator tradition~\cite{LT}. Our saving comes from
treating one short path with two ordered searches.
A path orders its vertices, so a walk leaving the path can be studied
by asking how late on the path one can start and still reach the end
of the walk cheaply. The following result uses the same order directly.

\begin{mainresult}[Directed skew multicut]\label{thm:skew}
In any digraph with arc prices, let the demand list be
\begin{equation}\label{eq:skew}
 \dem=\{(p_i,t_j):1\le j\le i\le k\},\qquad k\ge 1 .
\end{equation}
Assume the endpoints of each demanded pair are distinct.
For every feasible path-LP vector \(x\) there is a random multicut
\(F\) with \(\Pr[e\in F]\le 12L_k x_e\) on each arc.
Consequently \(\IP\le 12L_k\LP\), an \(O(\log\log k)\) gap as
\(k\to\infty\). Sources or targets may repeat.
\end{mainresult}

Chekuri, Kamath, Kannan, and Viswanath~\cite[Theorem~4]{CKKV}
proved the \(4\ln(k+1)\) upper bound for Triangle-Cast.
Chekuri and Madan~\cite[Question~1]{CM} discuss this bound and ask
about improvements. Theorem~\ref{thm:skew} reduces the upper bound
to \(O(\log\log k)\). In the other direction,
Lupini~\cite[Theorem~1.1 and \S 2]{Lupini} proved an
\(\Omega(\log_2^* k)\) gap even with unit arc costs.
Section~\ref{sec:skew} relates the two index conventions and recalls
the equivalence with edge linear cut.

\paragraph{Why two thresholds help.}
We assign a label to each vertex by binary search over suffixes of the
source list. A label \(j\) accepts the indices through \(j\) and
rejects the rest. It must accept every index with zero suffix
distance and reject every index with distance at least a chosen
cutoff. At intermediate distances either decision may be feasible.
We use this freedom to return the pivot itself when the distance lies
between two random thresholds. For an arc shorter than one third of
the cutoff, only a first disagreement in the wrong order can cause
an inversion. We charge a low crossing to a stop at the head and a
high crossing to one at the tail, up to a small error per visit.
Each endpoint stops at most once.
The search still uses \(O(\log n)\) comparisons on a separator path,
but its loss falls from \(O(\log n)\) to \(O(\log\log n)\).
A balanced planar recursion supplies the other logarithm.

\subsection{Lower bounds and the role of treewidth}

Already at treewidth three, simple planar acyclic digraphs require loss
\(\Omega(\log n/\log\log n)\). Thus the two bounds on \(C(n)\), and
equivalently on the worst planar gap, differ by at most a factor of
\(O((\log\log n)^2)\). We give the exact lower-bound instances below.
Here \(k\) is a branching factor, independent of the list length
in Theorem~\ref{thm:skew}.

\begin{theorem}\label{thm:main}
For integers \(k\ge 2\) and \(h\ge 1\), there is a simple planar directed
acyclic graph \(G_{k,h}\) on \(n=2(k^{h+1}-1)/(k-1)\) vertices, with
positive arc prices and \((k^h-1)/(k-1)\) ordered demands having pairwise
distinct endpoints. The underlying graph has treewidth three except
for \(G_{2,1}\), which has treewidth two. The path relaxation and
minimum multicut have values
\begin{equation}\label{eq:optima}
  \LP=k^{h-1}, \qquad \IP=k^h-(k-1)^h.
\end{equation}
For the length vector of our optimal fractional solution, the least
quasipartition loss at unit scale is
\begin{equation}\label{eq:ratio}
  \loss=\frac{\IP}{\LP}=k\bigl[1-(1-1/k)^h\bigr].
\end{equation}
Both optima are unchanged if we demand separation of every ordered pair
at original distance at least one.
\end{theorem}

\begin{theorem}\label{thm:grid}
Let \(k,h,n\) be as in Theorem~\ref{thm:main}. On the full
\(n\)-by-\(n\) square grid directed north and east there are
nonnegative arc prices, nonuniform lengths and ordered demands
giving the same values in~\eqref{eq:optima} and~\eqref{eq:ratio}.
For both the recursive graphs and the grids, one can choose strictly
positive lengths for which the loss is at least
\[
  \frac{k^h-(k-1)^h}{k^{h-1}+1}.
\]
\end{theorem}

Taking \(h=k\) gives an integrality gap and a loss of at least
\((1-e^{-1})k\) for the original lengths. In terms of the number \(N\)
of vertices of either family, both lower bounds are
\(\Omega(\log N/\log\log N)\). The lower bound on loss has the same
order after the positive perturbation. The treewidth bound concerns
the recursive graph \(G_{k,h}\). The full grids form a separate
planar family.

\paragraph{Why the gap grows.}
Give each subgraph two poles. A path between them can use any one
of its \(k\) children. An internal demand starts just
after the entrance pole and ends just before the exit pole. Its paths
must use all \(k\) children in order. With the connecting arcs intact,
a single surviving leaf keeps the poles of every ancestor connected.
Separating the demand at each ancestor eliminates at least one entire
branch. After \(h\) levels at most \((k-1)^h\) leaves survive.
Fractionally, length \(1/k\) on every leaf suffices at every level.
With all connecting arcs intact, the short list of internal demands controls
\emph{all} distant pairs, even pairs deep inside different branches.

\paragraph{Prior work and the width threshold.}
M\'emoli, Sidiropoulos, and Sridhar~\cite{MSS} obtained logarithmic
loss at fixed treewidth. Sridhar~\cite[\S 6.1]{Sridhar} asked
whether constant loss holds at treewidth three and on planar graphs.
Theorem~\ref{thm:main} answers both questions negatively.
For the positive direction of the next corollary we use the
published quasipartition bound of Salmasi, Sidiropoulos, and
Sridhar~\cite{SSS} (SODA 2019) for treewidth at most two. Their separate
bound for each fixed pathwidth is used only in the remark below.
Section~\ref{sec:definitions} translates their conventions.

\begin{corollary}
Fix an integer \(r\ge 1\). Among digraphs of underlying treewidth at most \(r\),
the directed edge multicut path-LP gap and the quasipartition loss
are bounded by constants if and only if \(r\le 2\). This holds even
when the class is restricted to planar acyclic digraphs.
\end{corollary}

For \(r\le 2\), the cited width-two bound and
Proposition~\ref{prop:separation} give both constants.
For \(r\ge 3\), take \(h=k\) in Theorem~\ref{thm:main}.
The gap and loss grow at least as \((1-e^{-1})k\) even on
planar directed acyclic graphs of treewidth three. This direction
is self-contained.

If the examples with \(h=k\) had pathwidth at most some fixed \(p\),
the second quasipartition bound of~\cite{SSS} would bound their
loss by a constant depending only on \(p\), a contradiction.
Independently, Proposition~\ref{prop:tw} in
Section~\ref{sec:twupper} proves \(4(w+1)H_n\) for treewidth
at most \(w\), without assuming planarity.

The following ranges apply to both the
worst gap and the worst loss on \(n\) vertices. The first row concerns
directed acyclic graphs (DAGs) of treewidth exactly three.
Section~\ref{sec:entropy} gives the parameter choice and isolated-vertex
padding that yield the lower bounds for every sufficiently large \(n\).
\[
\begin{array}{lcc}
\text{Graph class} & \text{Lower bound} & \text{Upper bound}\\ \hline
\text{Planar DAGs of treewidth three}
 & \Omega(\log n/\log\log n) & O(\log n)\\
\text{All planar digraphs}
 & \Omega(\log n/\log\log n) & O(\log n\,\log\log n)
\end{array}
\]

\paragraph{Scope.}
Earlier lower bounds of Saks, Samorodnitsky, and Zosin~\cite{SSZ}
and Chuzhoy and Khanna~\cite{CK06,CK09} concern the multicut relaxation
on general directed networks. Here planarity, acyclicity and
treewidth three hold simultaneously in the lower bound.
An and Filtser~\cite{AF} distinguish bounds on all reachable
pairs from bounds within strongly connected components.
Bringmann, Fischer, Haeupler, and Latypov~\cite{BFHL} control
component diameters. In a directed chain each strongly connected
component is a singleton, yet the first vertex can reach the last
at distance at least one. Here every surviving directed
path must have endpoints at original distance less than one
after normalization. Chekuri and Jain~\cite{CJ} study the
node-weighted planar problem.

All the cuts in our theorems pay for
\emph{directed edges}, also called arcs. We make no claim for
vertex-weighted variants, directed sparsest cut or the uniform
multicommodity flow-cut gap.
We prove Theorems~\ref{thm:planar}, \ref{thm:skew},
\ref{thm:main}, \ref{thm:grid} and~\ref{thm:entropy} and
Proposition~\ref{prop:tw} here. The width-two implication and
the pathwidth remark use the two published bounds in~\cite{SSS}.
No proof uses a preprint as a premise.

\paragraph{Organization.}
Section~\ref{sec:ordered} proves Theorem~\ref{thm:skew} by ordered
search and derives the two short-path tests used in
Sections~\ref{sec:layers}--\ref{sec:planarsep} to prove
Theorem~\ref{thm:planar}.
The independent construction in Section~\ref{sec:construction}
(drawing and width in Sections~\ref{sec:drawing} and~\ref{sec:width})
leads to exact optima and validity for all far pairs in
Sections~\ref{sec:optima}--\ref{sec:loss}, then to price and length
variants and the full grid in Sections~\ref{sec:variants}--\ref{sec:grid}.
Sections~\ref{sec:entropy} and~\ref{sec:verification} give the sharp
asymptotic loss for zero-length fans and the finite checks,
respectively, and Appendices~\ref{app:balls}--\ref{app:cylinder}
examine local ball cuts, cycles and equal-length grids.

\section{Path lengths and bounded quasipartitions}\label{sec:definitions}

Let \(G=(V,A)\) be a finite digraph with \(n=|V|\ge 1\).
Loops may always be kept. We ignore them when constructing cuts and
use \emph{directed cycle} for a cycle on at least two vertices in
Appendix~\ref{app:controls}. All metric operations respect the directions
of arcs and distinguish parallel arcs. Paths are simple unless stated
otherwise. Removing cycles from a walk preserves its endpoints and
cannot increase its length. Write \(c_e\ge 0\) for arc prices
and \(c(F)=\sum_{e\in F}c_e\). Let \(\dem\) be a set of ordered pairs
of distinct vertices. Write \(\mathcal P\) for the set of directed
paths whose endpoints, in order, form a pair in \(\dem\).
The path relaxation and its packing dual are
\begin{align}
  \LP &= \min_{x\ge 0}\left\{
    \sum_{e\in A}c_e x_e \ \middle|\,
    \sum_{e\in P}x_e\ge 1 \quad(P\in\mathcal P)\right\},
    \label{eq:primal}\\
  \mathrm{Pack} &= \max_{y\ge 0}\left\{
    \sum_{P\in\mathcal P} y_P \ \middle|\,
    \sum_{P\ni e} y_P\le c_e \quad(e\in A)\right\}.
    \label{eq:dual}
\end{align}
We use only weak duality, obtained by multiplying each path inequality
by \(y_P\) and summing. Restricting \(x\) to be binary gives the
minimum multicut price \(\IP\). The bounds \(x_e\le 1\) are optional
in~\eqref{eq:primal}, since truncation at one preserves feasibility.
Prices specify the optimization problem. A fixed length vector is
additional data when asking for a quasipartition.

\paragraph{Scale and reachability.}
Divide nonnegative input lengths \(\lambda\) by a scale \(D>0\) and put \(\ell=\lambda/D\).
Let \(d\) denote shortest directed distance for
\(\ell\) in the \emph{original} graph, with value \(+\infty\) for an
unreachable pair. A pair is \emph{far} if \(d(u,v)\ge 1\).
A deletion set \(F\subseteq A\) is valid if every pair reachable in
\(G-F\) has \(d(u,v)<1\). The marginal requirement is
\begin{equation}\label{eq:marginal}
  \Pr[e\in F]\le C\ell(e) \qquad(e\in A).
\end{equation}
We minimize \(C\ge 0\) over distributions supported on valid sets.
The minimum exists by finiteness and compactness. A finite bound is
always possible by deleting every positive-length arc.

A unit-bounded directed quasipartition is a reflexive, transitive
relation \(R\) on \(V\) such that \((u,v)\in R\) implies \(d(u,v)<1\).
A distribution is \(C\)-Lipschitz if
\(\Pr[(u,v)\notin R]\le C d(u,v)\) for every pair at finite distance.
The optimal constants agree. From \(F\), take the reachability
relation in \(G-F\), including empty paths. If a pair is lost, a fixed
original shortest path for it must be hit. A union bound gives the
Lipschitz inequality. Conversely, delete every arc whose ordered
endpoints lie outside \(R\). Transitivity gives validity and
\(d(u,v)\le\ell(u,v)\) gives~\eqref{eq:marginal}.

\paragraph{Conventions for the width bounds.}
We explain how the two quasipartition bounds of~\cite{SSS} apply here.
An upper bound stated with a non-strict diameter condition at every
scale gives a strict bound here by using scale \(D/2\), losing at most
a factor of two. Write \(C'\) for the resulting constant.
To obtain a simple bidirected graph with positive lengths, first
ignore loops and retain only a shortest arc in each nonempty class
of parallel arcs with the same orientation.
In each weak component add missing reverse arcs of normalized length
\(2\) and increase each retained length by \(\delta>0\).
This makes all distances within the component finite and preserves
the underlying simple graph. Every originally far pair stays far,
since a path either uses a new arc of length \(2\) or has only
increased in length.

Combine the component relations, leaving pairs in different components
unrelated. Project each outcome onto the original arcs by the endpoint
rule above, applying it to every parallel copy. The resulting set is
valid, and arc \(e\) has deletion probability at most
\(C'(\ell(e)+\delta)\) by the choice of a shortest copy.
As \(\delta\downarrow0\), take a convergent subsequence in the finite
probability simplex on valid sets. Its limit satisfies the bound
\(C'\ell(e)\) on every arc, including those of length zero.

\paragraph{\texorpdfstring{F\kern0.04em rom}{From} prices to marginals.}
Chekuri and Jain~\cite[p.~4]{CJ} note the uniform equivalence
between multicut gap bounds and bounds on deletion marginals
via Carr and Vempala's randomized metarounding~\cite{CV}.
We include a direct finite-dimensional proof, allowing zero
prices and lengths.

\begin{proposition}\label{prop:separation}
For a fixed length vector and \(C\ge 0\), a distribution
satisfying~\eqref{eq:marginal} exists on the valid sets if and only if,
for every \(c\ge 0\), there is a valid set \(F\) with
\begin{equation}\label{eq:price}
  c(F)\le C\sum_{e\in A}c_e\ell(e).
\end{equation}
Consequently, on any graph class, the inequality \(\IP\le C\LP\)
for all demands and prices is equivalent to a loss bound \(C\) for all
lengths and scales.
\end{proposition}

\begin{proof}
Taking expectations gives~\eqref{eq:price}. Conversely, let \(K\) be
the convex hull of the incidence vectors of valid sets and put
\(b=C\ell\). This hull is nonempty, since deleting every arc is valid,
and is compact as the continuous image of a finite probability simplex.
Choose \(z\in K\) minimizing
\[
 f(z)=\tfrac12\sum_{e\in A}\max\{z_e-b_e,0\}^2.
\]
If \(f(z)=0\), a convex combination representing \(z\) gives the
distribution. Otherwise \(c=(z-b)_+\) is nonnegative and nonzero.
For \(y\in K\), the right derivative of \(f(z+t(y-z))\) at \(t=0\)
is nonnegative. Each summand is differentiable even at zero excess.
Thus \(c\cdot(y-z)\ge 0\), whence
\[
 c\cdot y\ge c\cdot z=c\cdot b+\sum_e c_e^2>c\cdot b.
\]
Applying this to every incidence vector contradicts~\eqref{eq:price}.

For the class statement, take all far pairs as demands. Their
multicuts are exactly the valid sets, and \(\ell\) is feasible
in~\eqref{eq:primal}. A gap bound gives~\eqref{eq:price}. In the
other direction, take any feasible vector \(x\) for any demand system
and use \(x\) as lengths. Every demand is far. A valid set satisfying
\eqref{eq:price} therefore separates the demands at price at most
\(C\sum_e c_e x_e\). Minimize over \(x\). Unreachable pairs impose no
constraints, and the argument allows zero prices and zero lengths.
\end{proof}

This equivalence concerns uniform bounds over all demands and prices.
For a particular demand list and a particular feasible length vector,
the ratio and loss need not coincide. Their equality in
Theorem~\ref{thm:main} requires a separate argument.
The price inequality also applies when the fractional optimum is zero.

\section{A randomized binary search on ordered sources}\label{sec:ordered}

Fix a cutoff \(B>0\). In this section \(G\) is arbitrary.
For a list \(p_1,\ldots,p_m\) of vertices, \(m\ge 1\), define the
truncated distance from its \(i\)th suffix by
\begin{equation}\label{eq:suffix}
 f_i(v)=\min\bigl\{B,\min_{i\le j\le m} d(p_j,v)\bigr\}
 \qquad (1\le i\le m).
\end{equation}
The values are nondecreasing in \(i\). For an arc \(uv\) of length
\(s=\ell(uv)\), following a path to \(u\) by \(uv\) gives
\begin{equation}\label{eq:onesided}
 f_i(v)\le f_i(u)+s .
\end{equation}
If \(f_i(u)=B\), the inequality holds by truncation, even when no
source in the suffix reaches \(u\). Repetitions in the list have no
effect on either argument.

We seek a label \(g(v)\) between the last index with \(f_i(v)=0\)
and the last index with \(f_i(v)<B\), counting an empty maximum as
zero. The interval can be wide. Our aim is to coordinate the choices
so that a label rarely decreases along a short arc.

\subsection{Threshold distributions}

For an interval of width \(w>0\) and an integer \(q\ge 1\), split
the interval into \(q\) equal bins, numbered from \(0\) to \(q-1\)
in increasing order. Put \(\epsilon_q=1/(2^q-1)\). The
\emph{increasing law} assigns mass \(2^j\epsilon_q\) to bin \(j\),
uniformly within the bin. Its reflection is the \emph{decreasing law}.
All laws are continuous. We take their support intervals open and
may disregard the finitely many ties of a threshold with a test value.

\begin{lemma}\label{lem:law}
For real \(a\le b\) and a threshold \(R\) with the indicated law,
\begin{align}
 \Pr[a\le R\le b]
 &\le \frac{q(b-a)}{w}\bigl(\Pr[R<b]+\epsilon_q\bigr)
 &&\text{(increasing)},\label{eq:rising}\\
 \Pr[a\le R\le b]
 &\le \frac{q(b-a)}{w}\bigl(\Pr[R>a]+\epsilon_q\bigr)
 &&\text{(decreasing)}.\label{eq:falling}
\end{align}
\end{lemma}

\begin{proof}
In bin \(j\) the increasing density is \(q2^j\epsilon_q/w\).
The total mass below this bin is \((2^j-1)\epsilon_q\).
For each bin meeting \([a,b]\) in positive length, this lower mass
is at most \(\Pr[R<b]\). Thus the density on the intersection is
at most \(q(\Pr[R<b]+\epsilon_q)/w\). Integrating proves
\eqref{eq:rising}, including any part of the interval outside the
support, where the density is zero. Reflection proves~\eqref{eq:falling}.
\end{proof}

\subsection{The ordered-source lemma}

\begin{lemma}[Ordered sources]\label{lem:ordered}
For any integer \(q\ge L_m\) there are jointly distributed labels
\(g(v)\in\{0,\ldots,m\}\) satisfying, for every \(v\) and \(1\le i\le m\),
\begin{equation}\label{eq:admissible}
 f_i(v)=0\ \Longrightarrow\ g(v)\ge i,\qquad
 g(v)\ge i\ \Longrightarrow\ f_i(v)<B .
\end{equation}
For each arc \(uv\),
\begin{equation}\label{eq:inversion}
 \Pr[g(u)>g(v)]\le \frac{12q}{B}\ell(uv).
\end{equation}
\end{lemma}

\begin{proof}
Start every vertex at the integer interval \([0,m]\). At a singleton
return its element. At every nonsingleton \([l,r]\) put
\(i=\lfloor(l+r+1)/2\rfloor\). Draw \(R_-\) from the increasing law
on \((0,B/3)\) and \(R_+\) from the decreasing law on \((2B/3,B)\),
each with \(q\) bins. Use independent draws for the two thresholds and
for different nodes of the search tree. All vertices visiting the
same node share its two thresholds. Apply the following rule.
\[
\begin{array}{lll}
 \text{Test at }v & \text{Action} & \text{Possible outputs}\\ \hline
 f_i(v)\ge R_+ & \text{search }[l,i-1] & [l,i-1]\\
 R_-<f_i(v)<R_+ & \text{return }i & \{i\}\\
 f_i(v)\le R_- & \text{search }[i,r] & [i,r]
\end{array}
\]
Each continuation leaves at most half the options, rounded up, so
there are at most \(H_m\) comparisons. At every visited interval
\(l>0\) implies \(f_l(v)<B\), and \(r<m\) implies \(f_{r+1}(v)>0\).
The right and left continuations preserve these invariants,
respectively, by the supports of the thresholds. At a middle stop
we have \(0<f_i(v)<B\). Monotonicity of the suffix distances now
gives~\eqref{eq:admissible} at both kinds of return.

Fix \(uv\) and put \(s=\ell(uv)\). For \(s\ge B/3\) the right side
of~\eqref{eq:inversion} is at least one. Otherwise follow the two
searches until their actions first differ or they terminate together.
Condition on a visit to a common comparison. Its thresholds are still
fresh, and we write \(a=f_i(u)\), \(b=f_i(v)\).
Order the actions as left, stop, right, as in the table. Every possible
output of an earlier action is at most every output of a later one,
even though stop and right can both return \(i\).
An inversion requires that at the first difference the tail take a
higher action than the head. This requires \(a<b\) and a threshold
in \([a,b]\). By~\eqref{eq:onesided}, \(b-a\le s\).

If the low threshold can cross \([a,b]\) with positive probability,
then \(a<B/3\), so \(b<2B/3\). Whenever \(R_-<b\) the head stops,
since \(R_+>2B/3\). Equation~\eqref{eq:rising} bounds the conditional
low crossing probability by
\[
 \frac{3qs}{B}\bigl(\Pr[v\text{ stops here}\mid\text{visit}]+\epsilon_q\bigr).
\]
If the high threshold can cross, \(b>2B/3\) and \(a>B/3\).
Now \(R_+>a\) forces the tail to stop. Equation~\eqref{eq:falling}
gives the same bound with \(u\) in place of \(v\). In either argument
a crossing of probability zero already satisfies the estimate.

Multiply by the probability of a common visit and sum over nodes.
Each endpoint can stop at most once during the common comparisons.
Their expected number of common comparisons is at most \(H_m\).
Since \(2^q-1\ge H_m\), we obtain
\[
 \Pr[g(u)>g(v)]
 \le \frac{3qs}{B}\bigl(2+2H_m\epsilon_q\bigr)
 \le \frac{12qs}{B}.
\]
This is the only step that sums probabilities over the search tree.
\end{proof}

\paragraph{A one-threshold comparison.}
Drop the stop action and use one fresh uniform
threshold on \((0,B)\) per search node, shared by all visiting
vertices. Go right below the threshold and left above it. The
endpoint invariants still give~\eqref{eq:admissible}. At a common
comparison a first difference in the wrong order has probability
at most \(s/B\) by~\eqref{eq:onesided}. Summing this bound over
the search depth gives \(H_m s/B\). Taking \(q=L_m\) in
Lemma~\ref{lem:ordered} replaces the factor \(H_m\) by \(12L_m\).
The shared-radius example in Appendix~\ref{app:balls} illustrates a
different issue with directly cutting ball boundaries at all sources.

\subsection{Ordered demands in arbitrary digraphs}\label{sec:skew}

\begin{proof}[Proof of Theorem~\ref{thm:skew}]
Take a feasible \(x\) in~\eqref{eq:primal} as the length vector.
Apply Lemma~\ref{lem:ordered} with \(B=1\), \(m=k\), \(q=L_k\)
and sources \(p_1,\ldots,p_k\). For each \(j\), feasibility gives
\(d(p_i,t_j)\ge 1\) for every \(i\ge j\). Hence \(f_j(t_j)=1\).
On the other hand \(f_i(p_i)=0\). By~\eqref{eq:admissible},
\[
 g(p_i)\ge i\ge j>g(t_j)\qquad(1\le j\le i\le k).
\]
Delete every arc on which the label decreases. A surviving path has
nondecreasing labels, so all demands are separated simultaneously.
Equation~\eqref{eq:inversion} gives the asserted arc probabilities.
Taking expectations yields
\(\IP\le \E[c(F)]\le 12L_k\sum_e c_e x_e\).
Minimizing over \(x\) proves the result, including zero optimum.
\end{proof}

\paragraph{Terminal conventions.}
Triangle-Cast~\cite{CKKV} uses the order in~\eqref{eq:skew}.
In the opposite convention used by Chekuri and Madan~\cite{CM}
and Lupini~\cite{Lupini}, demands have \(i\le j\).
Reindexing both lists by \(a\mapsto k+1-a\) gives \(j\le i\).
Ordered edge terminals were studied by Erbacher, Jaeger, Talele,
and Teutsch~\cite{EJTT}. For the earlier linear-cut bounds see
B\'erczi, Chandrasekaran, Kir\'aly, and Madan~\cite{BCKM}.
We spell out the known equivalence with skew multicut
(see also~\cite{Lupini}) to check that finite prices preserve
both optima.

For the strict-order formulation of edge linear cut, take ordered
disjoint terminal sets \(T_1,\ldots,T_r\), \(r\ge 2\), and forbid all paths
from \(T_a\) to \(T_b\) for \(a<b\). Use \(k=r-1\).
For each \(i\) add a new source \(p_i\) with arcs to every vertex of
\(T_{r-i}\), and for each \(j\) a new sink \(t_j\) with arcs from
every vertex of \(T_{r-j+1}\). Then \(r-i<r-j+1\) exactly when
\(j\le i\). Equivalently one can use distances from the source sets
directly in~\eqref{eq:suffix}.

Conversely, give each \(p_i\) a new source copy \(p'_i\) with an arc
to \(p_i\) and each \(t_j\) a new sink copy \(t'_j\) with an arc from
\(t_j\). Order the singleton terminal sets as
\[
 p'_k,t'_k,p'_{k-1},t'_{k-1},\ldots,p'_1,t'_1 .
\]
Only paths from source copies to sink copies can connect distinct
terminals. The forbidden ones project exactly to~\eqref{eq:skew}.

In both constructions the added arcs may be assigned price
\(1+\sum_{e\in A}c_e\). Deleting all original arcs costs less than
one added arc and suffices, so an optimal integral cut uses only
original arcs. Any feasible old length vector extends by zeros.
Conversely, if the added arcs have total fractional length \(\delta\),
set those lengths to zero and increase every old length by \(\delta\).
Each forbidden path uses an old arc, so feasibility is preserved
and the objective cannot increase. This proves equality of both
optima under the reductions.

\subsection{Walks that meet a short path}\label{sec:shortpath}

\begin{lemma}\label{lem:path}
Let \(P=(p_1,\ldots,p_m)\) be a directed path of length at most \(B\)
in \(G\), allowing a singleton. For any \(W\subseteq V\), two
applications of Lemma~\ref{lem:ordered} with \(q=L_n\) mark arcs
of \(G[W]\) with probability at most \(24L_n\ell(e)/B\) per arc.
Every unmarked walk in \(G[W]\) meeting \(P\) has endpoints at
original distance less than \(4B\).
\end{lemma}

\begin{proof}
Use the vertices of \(P\) in order. Mark arcs of \(G[W]\) on which
the label decreases. If an unmarked \(p_i\leadsto y\) lies in \(G[W]\),
then \(g(y)\ge g(p_i)\ge i\). Some \(j\ge i\) has \(d(p_j,y)<B\).
Follow the original path from \(p_i\) to \(p_j\) and then a shortest
path to \(y\). This gives \(d(p_i,y)<2B\).
Apply the rule independently in the reversed graph with \(P\)
reversed and translate the marks back. A surviving \(x\leadsto p_i\)
then has \(d(x,p_i)<2B\). Splitting a walk at any meeting vertex
proves the distance assertion. The union bound and~\eqref{eq:inversion}
give the marginal estimate, since \(m\le n\).
\end{proof}

Only the arcs being marked are restricted to \(W\). The path \(P\)
and the distance witnesses may leave \(W\). In particular, later
recursive calls can use the original paths even when some path vertices
have ceased to be active.

\section{Alternating layers and short tree paths}\label{sec:layers}

We now prove the planar bound. Work with normalized lengths
\(\ell=\lambda/D\) and abbreviate the parameters in~\eqref{eq:levels} by
\[
 B=1/5,\qquad H=H_n,\qquad L=L_n,\qquad M=M_n .
\]
Following Thorup's alternating in- and out-layers~\cite{Thorup},
we group consecutive layers into windows. For the directed multicut
setting see~\cite{KS} and~\cite[pp.~3--4]{CJ}. We prove the
first-contact estimate and the two-run cover below.

\subsection{The layer process}

Delete every arc of length at least \(B/2\), and call the remaining
digraph \(J\). Each deleted arc satisfies \(1\le 2\ell(e)/B\).
In each weak component of \(J\) choose a root
\(o\) and start with \(S_{-1}=\{o\}\). Starting at \(i=0\), even for
a singleton component, draw a fresh decreasing-law radius \(R_i\)
on \((B/2,B)\) with \(M\) bins. Define
\begin{equation}\label{eq:layers}
 S_i=
 \begin{cases}
  \{v:d_J(v,S_{i-1})\le R_i\} & i\ \text{even},\\
  \{v:d_J(S_{i-1},v)\le R_i\} & i\ \text{odd}.
 \end{cases}
\end{equation}
Distances to or from a set are minima over that set. At an even step
mark all arcs of \(J\) entering \(S_i\) from outside. At an odd step
mark all arcs leaving \(S_i\). Use the fixed graph \(J\) for every
step, including all previously marked arcs. Stop at the first index
\(t\) for which \(S_t\) covers the component. Write
\[
 X_0=S_0,\qquad X_i=S_i\setminus S_{i-1}\ (1\le i\le t),
 \qquad X_{t+1}=\varnothing .
\]
Empty layers retain their indices. In particular \(o\) belongs to
\(X_0\).

The prefixes are nested and weakly connected. Every new vertex has
a directed witness to or from the preceding prefix of length at most
\(R_i\). Each vertex of the witness outside that prefix satisfies the
same distance test, by nonnegativity. If a proper prefix fails to
grow in one step, a boundary edge of the weak component exists. The
next step grows the prefix, since it uses the opposite direction and
every arc of \(J\) has length less than \(B/2\).
There are at most \(1+2(n-1)\le 2n\) steps, counting step zero.

\begin{lemma}[First contact]\label{lem:layers}
The probability that an arc \(e\) is deleted initially or marked by
the layer process is at most \(4M\ell(e)/B\).
\end{lemma}

\begin{proof}
Consider a short arc \(uv\) of length \(s<B/2\). Condition on the
history before a step and set
\[
 (a,b)=
 \begin{cases}
 (d_J(v,S_{i-1}),d_J(u,S_{i-1})) & i\ \text{even},\\
 (d_J(S_{i-1},u),d_J(S_{i-1},v)) & i\ \text{odd}.
 \end{cases}
\]
Marking requires \(a\le R_i<b\). If \(a\) is infinite this cannot
happen. Otherwise \(b\le a+s\). When either endpoint was already in
the prefix, \(b=0\) or \(a=0\) with \(b\le s<B/2\), so marking is
again impossible.

In all other cases \(R_i>a\) brings at least one endpoint into the
prefix for the first time. Write \(E_i\) for the event that the
prefix first meets \(\{u,v\}\) at step \(i\). Applying the decreasing
law of Lemma~\ref{lem:law} when \(b>a\) gives
\[
 \Pr[uv\text{ marked at }i\mid\text{history}]
 \le \frac{2Ms}{B}
 \bigl(\Pr[E_i\mid\text{history}]+\epsilon_M\bigr).
\]
For \(b\le a\) the left side is zero. Average over histories and
sum over executed steps. First contact occurs at most once, including
the possibility that the seed already meets the arc. Hence the
probability of ever marking \(uv\) is at most
\[
 \frac{2Ms}{B}(1+2n\epsilon_M)\le \frac{4Ms}{B},
\]
since \(2^M-1\ge 2n\). Initially deleted arcs undergo no layer tests,
and their deterministic bound is smaller.
\end{proof}

\subsection{Windows of two consecutive layers}

\begin{lemma}\label{lem:windows}
Every unmarked arc of \(J\) joining different layers goes from an
even layer to an adjacent odd layer. Every walk surviving these
marks lies in at least one window \(X_i\cup X_{i+1}\), \(0\le i\le t\).
Each arc belongs to at most two windows.
\end{lemma}

\begin{proof}
If the tail is earlier, its layer must be even, since an odd step
would mark the arc leaving its prefix. The next step expands outwards,
so it includes the head by the shortness of the arc. If the head is
earlier, its layer must be odd, since even steps, including step zero,
mark incoming arcs. The next expansion includes the tail.
A walk can therefore change layers at most once. A walk wholly in
one layer is covered even when the layer is last, and each vertex
belongs to at most two indexed windows.
\end{proof}

For each nonempty window build a connected simple plane graph \(K\).
Use the undirected graph underlying \(J[S_{\min(i+1,t)}]\).
For \(i>0\), contract the connected prefix \(S_{i-1}\) to a dummy
root. For \(i=0\), keep \(o\) as root and contract nothing.
Discard loops and duplicate undirected edges. Connectivity follows
from that of the prefixes, and we may contract along a spanning
tree of the prefix by shrinking its edges in the drawing.
The real vertices of \(K\) are precisely the vertices of the window.
We use \(K\) only for selecting separators. All distances in the
ordered-source tests will still be measured in \(G\) or its reversal.

\begin{lemma}\label{lem:treepaths}
There is a rooted spanning tree \(T\) of \(K\) such that the real
vertices on each root path are covered by at most two directed
paths in \(J\), each of length at most \(B\).
\end{lemma}

\begin{proof}
Within each layer, for every newly added vertex choose a shortest
witness in~\eqref{eq:layers} with the fewest arcs among shortest
witnesses. Use the next vertex towards the preceding prefix as its
parent, following the witness backwards for an outward expansion.
For layer zero use the seed as the preceding prefix and give the
seed no parent. The pair consisting of distance to or from the prefix
and hop count decreases lexicographically at every parent step
within the layer. Indeed, a better remaining witness at the parent
would improve the chosen one, and the hop count breaks ties on
zero-length arcs. The parent chain thus reaches the prefix, with
total length equal to the chosen distance by telescoping.

After contraction every chain reaches the root, so the parent edges
give a spanning tree. A root path has at most one run in each of
the two layers. Within a run the arcs are consistently directed,
towards the prefix for an even layer and away for an odd layer.
Each run has length at most \(B\), being part of a witness chain.
Omit any dummy root and omit the edge between runs. The two runs
cover all real vertices of the path, counting a single vertex as
a path of length zero. No contracted edge serves as a metric shortcut.
\end{proof}

\section{Balancing the active vertices}\label{sec:planarsep}

A recursive call works on a set \(W\) of active vertices in a window.
We retain the entire plane graph \(K\) and its tree \(T\) throughout
the recursion. A root path may pass through vertices outside \(W\),
which is why the distinction between the path and the arcs tested in
Lemma~\ref{lem:path} matters.

\subsection{A plane separator for an arbitrary spanning tree}

We give the tree--cotree argument for a weighted planar separator
in the tradition of Lipton and Tarjan~\cite{LT} and Thorup~\cite{Thorup}.
Here the spanning tree is prescribed and only \(W\) carries weight.

\begin{lemma}\label{lem:plane}
Let \(K\) be a connected simple plane graph, \(T\) any rooted spanning
tree of \(K\), and \(W\) any nonempty subset of its vertices. There
are at most three paths in \(T\) starting at the root whose union
\(U\) leaves at most \(|W|/2\) vertices of \(W\) in every component
of \(K-U\).
\end{lemma}

\begin{proof}
For at most two vertices, take paths to all vertices. Otherwise view
the drawing on the sphere. In each face place a new vertex and join
it by spokes to all successive corners of the boundary walk, in
their cyclic order. The spokes to repeated occurrences of a vertex
may be parallel. This triangulates the drawing, including the two
sides of any bridge.

To see where to draw the spokes, thicken a spanning tree into a disk,
attaching a strip and a disk for each new leaf. Its complement on
the sphere is a disk with the boundary occurrences kept separate.
Insert the remaining edges one by one in their given embedding.
Each splits a disk into two along a simple arc. The resulting disks
allow the spokes to be drawn in order without crossings. Extend \(T\)
to a spanning tree \(T'\) by choosing one spoke at each new vertex,
which then becomes a leaf.

In the triangulation form a graph on faces by joining adjacent faces
across exactly the edges outside \(T'\). This graph is a tree.
Indeed, start with the single face of \(T'\) and insert the other
edges in their prescribed positions. Each insertion splits one face
into two, joins the new faces across the inserted edge and redistributes
the old adjacencies. Replacing one vertex of a tree by two adjacent
vertices in this way preserves the tree property.

Assign one unit of weight for each vertex of \(W\) to any incident
triangle. There is a triangle \(f\) such that every branch of the
face tree after removing \(f\) has weight at most \(|W|/2\).
Starting anywhere, move into a branch of weight greater than half
while one exists. The reverse side then has weight less than half,
so the walk cannot backtrack and terminates in a finite tree.

Take the paths in \(T'\) from the root to the three corners of \(f\).
Fix a branch of the face tree at \(f\). Consider the set of primal
edges having one incident face in the branch and the other outside.
Exactly one of these edges is outside \(T'\), namely the edge \(e\)
dual to the attachment of the branch at \(f\). At each vertex the
branch membership of incident faces switches an even number of
times in cyclic order. Hence the boundary edge set has even degrees.
It is contained in \(T'\cup\{e\}\) and includes \(e\), so it consists
precisely of \(e\) and the tree path joining its endpoints. In fact
the symmetric difference with this cycle is an even subgraph of
a tree, which is empty by successive leaf removal. Both endpoints
of \(e\) are corners of \(f\), so all vertices of this boundary lie
on the chosen paths.

A vertex outside the paths is not incident to \(f\), and all its
incident faces lie in one branch. Adjacent vertices outside the paths
have the same branch by their common incident face. Every remaining
component therefore receives its active weight from a single branch.
Drop any final new leaf from the paths. All original edges are present
in the triangulation, and the remaining paths use only edges of \(T\).
The same balance holds in \(K\).
\end{proof}

\subsection{Assembly of the planar cut}

\begin{proof}[Proof of Theorem~\ref{thm:planar}]
Condition on the layer process. In each nonempty window start with
\(W\) equal to its real vertices. At a nonempty call select \(U\)
by Lemma~\ref{lem:plane} for the current \(W\) in the fixed \(K,T\).
Cover the real vertices of the chosen root paths by at most six short
directed paths using Lemma~\ref{lem:treepaths}. For each path run the
two tests of Lemma~\ref{lem:path} on the arcs of \(J[W]\), using the
original distances in \(G\) and its reversal. Keep all marks.
Recurse on the vertex sets of the weak components of
\(J[W\setminus U]\). The recursion may be fixed before the labels
are drawn. Removing vertices here only determines which arcs the
tests examine. The output \(F\) consists of the initially deleted
arcs and the union of all marks.

Each child has at most \(\lfloor |W|/2\rfloor\) vertices. Indeed,
all its underlying edges occur in \(K-U\). Thus there are at most
\(H=\lceil\log_2(n+1)\rceil\) nonempty levels, counting the root.
By Lemma~\ref{lem:windows}, any surviving walk is contained in a
window. Starting at its first call, either the walk meets \(U\) or
it lies wholly in one child. The size bound forces a meeting at some
call. A short directed path covering the meeting vertex was tested
there on all the arcs of the walk. Lemma~\ref{lem:path} gives
original endpoint distance \(<4B=4/5<1\).

For any fixed layering an arc occurs in at most two windows and in
at most one active set per depth in each window. There are at most
six paths per call and two orientations per path. By the union bound
on~\eqref{eq:inversion}, the conditional marginal for these tests is
at most
\[
 (2\cdot H\cdot 6\cdot 2)\frac{12L}{B}\ell(e)
 =\frac{288HL}{B}\ell(e).
\]
Average over the layering and add the initial and layer contribution
of Lemma~\ref{lem:layers}. The resulting probability is at most
\[
 \frac{4M+288HL}{B}\ell(e)
 =(20M_n+1440H_nL_n)\frac{\lambda(e)}{D}.
\]
This proves~\eqref{eq:planar}. Reachability after deletion gives the
claimed quasipartition by Section~\ref{sec:definitions}. For the
multicut bound apply the construction at scale one with any feasible
path-LP vector as lengths. Every demand is far, and taking expectations
of the cut price then minimizing over feasible vectors proves the
claim.
\end{proof}

\subsection{An upper bound from a tree decomposition}\label{sec:twupper}

The separator recursion and the \(O(w\log n)\) order for \(w\ge1\)
go back to M\'emoli, Sidiropoulos, and Sridhar~\cite{MSS}
(see Theorem~8 and Algorithm~2 of the full version).
Here each bag vertex contributes two ball tests, each of which
marks arc \(e\) with probability at most \(2\ell(e)\).

\begin{proposition}\label{prop:tw}
On digraphs with underlying treewidth at most \(w\), the optimal loss
and path-LP gap are at most \(4(w+1)H_n\), regardless of planarity.
\end{proposition}

\begin{proof}
Take a tree decomposition with bags of size at most \(w+1\).
The bags cover the vertices and both endpoints of every edge, and
the bags containing any vertex form a connected subtree.
For an active set \(W\), put one unit of weight for each active
vertex on any bag containing it. The weighted-tree argument in
Lemma~\ref{lem:plane} gives a bag whose removal leaves weight at
most \(|W|/2\) in each branch. The subtrees of adjacent vertices
outside this bag intersect and avoid the bag. Every weak component
of the remaining active graph therefore has at most \(|W|/2\) vertices.

At each vertex \(p\) of the bag use independent uniform radii in
\((0,1/2)\) for an out-ball and an in-ball in the original normalized
metric. On active arcs mark the outgoing boundary of the out-ball and
the incoming boundary of the in-ball. For \(uv\) the first event
requires a radius in \([d(p,u),d(p,v))\), the second a radius in
\([d(v,p),d(u,p))\). Each interval has length at most \(\ell(uv)\)
when nonempty, by the directed triangle inequality. Infinite lower
endpoints give empty events. Each marking probability is at most
\(2\ell(uv)\). A surviving active walk through \(p\) must start in
the in-ball and end in the out-ball, so its endpoints have original
distance less than one.

Recurse on the remaining weak components as above. Every surviving
walk meets a bag while still wholly active. Each level tests an arc at most
twice at each of at most \(w+1\) centers. There are at most
\(H_n\) levels. This gives the marginal bound and hence the price
bound by Proposition~\ref{prop:separation}.
\end{proof}

\section{The recursive planar graph}\label{sec:construction}

We turn to the lower bound. In Sections~\ref{sec:construction}--\ref{sec:grid},
\(k\) again denotes the branching factor, \(L\) the leaf count and
\(M=L+1\) the price of a connecting arc. We use \(B\) for the number
of connecting arcs in Section~\ref{sec:variants}.

Index the complete ordered \(k\)-ary tree of height \(h\) by words
\(w\) of lengths \(0,\ldots,h\) over \(\{1,\ldots,k\}\). The root is
the empty word. Make two new vertices \(s_w,t_w\), called the first
and last \emph{poles}, for every word. All vertices are distinct.
Write \(G_w\) for the subgraph induced by words with prefix \(w\).
The whole graph at the root is \(G_{k,h}\).
Put
\[
  L=k^h,\qquad I=\frac{k^h-1}{k-1},\qquad M=L+1.
\]
Here \(L\) counts leaves and \(I\) counts internal words.

At a leaf put a single arc \(s_w\to t_w\) of price one and length
\(1/k\). At an internal word abbreviate \(a_i=s_{wi}\) and
\(b_i=t_{wi}\). Add the following \emph{connecting arcs}, all of
price \(M\) and length zero.
\begin{align*}
  s_w\to a_i,\quad b_i\to t_w &\qquad (1\le i\le k)
      &&\text{(fans)},\\
  b_i\to a_{i+1} &\qquad (1\le i<k)
      &&\text{(links)}.
\end{align*}
At this word impose the ordered demand \((a_1,b_k)\).
A demand adds no arc. There are no other arcs or demands.
In particular, an internal word has no direct arc from \(s_w\) to
\(t_w\). Figure~\ref{fig:recursive} illustrates the two uses of
the children.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.47cm,y=1cm,>=Stealth,baseline=(current bounding box.center)]
  \node (s) at (2.5,1.85) {\(s_w\)};
  \node (t) at (2.5,-1.85) {\(t_w\)};
  \foreach \i in {1,2,3}{
    \node (a\i) at ({2*\i-2},0) {\(a_{\i}\)};
    \node (b\i) at ({2*\i-1},0) {\(b_{\i}\)};
    \draw[->] (s) -- (a\i);
    \draw[->] (b\i) -- (t);
    \draw[->,thick,dashed] (a\i) -- (b\i);
  }
  \draw[->] (b1) -- (a2);
  \draw[->] (b2) -- (a3);
\end{tikzpicture}
\hspace{0.7cm}
\begin{tikzpicture}[x=0.070cm,y=0.070cm,baseline=(current bounding box.center)]
  \fill (-36,0) circle[radius=0.9pt] (36,0) circle[radius=0.9pt];
  \foreach \offset in {-24,0,24}{
    \draw (-36,0) -- (0,{\offset-6});
    \draw (0,{\offset+6}) -- (36,0);
    \begin{scope}[shift={(0,\offset)}]
      \fill (0,-6) circle[radius=0.85pt] (0,6) circle[radius=0.85pt];
      \draw (-5,0) -- (5,0);
      \foreach \j in {-4,0,4}{
        \draw (0,-6) -- ({\j-1},0);
        \draw ({\j+1},0) -- (0,6);
        \fill ({\j-1},0) circle[radius=0.65pt]
              ({\j+1},0) circle[radius=0.65pt];
      }
    \end{scope}
  }
  \draw (0,-18) -- (0,-6) (0,6) -- (0,18);
\end{tikzpicture}
\caption{Left, an internal word for \(k=3\). Each dashed arrow represents
a traversal of one child. The demand from \(a_1\) to \(b_3\) must follow
the middle row. Right, the straight-line drawing of \(G_{3,2}\) with
arrowheads omitted. The three children run from bottom to top.}
\label{fig:recursive}
\end{figure}

The graph is simple. It has \(I\) demands, \(L+(3k-1)I\) arcs and
\[
 n=2(L+I)=2\frac{k^{h+1}-1}{k-1}
\]
vertices. A pole can be a demand endpoint only at its unique parent,
so all demand endpoints are distinct.

\subsection{Order and paths}

List \(s_w\), the complete lists of its children from first to last,
and then \(t_w\). At a leaf use just its two poles in order.
Every arc points strictly forward in the root list. This proves
acyclicity, and every directed path stays in the closed interval of
its endpoint positions.

In particular, a path from \(s_w\) to \(t_w\) stays in \(G_w\).
The interval from \(a_1\) to \(b_k\) consists of precisely the child
lists. It contains neither parent pole, and its induced arcs are
exactly the child arcs and the links between consecutive children.
Therefore a demand path traverses each child from first pole to last,
in order, using every intervening link. Conversely, any choice of
one such path in each child concatenates with the links to give a
demand path. These statements continue to hold after arbitrary arc
deletions provided the paths and links used in the concatenation
survive.

\subsection{A straight-line plane embedding}\label{sec:drawing}

Use a closed diamond with center \(O\) and linearly independent
vectors \(P,Q\). Initially take the origin and the coordinate unit
vectors. In local coordinates \(O+XP+YQ\) the diamond is
\(|X|+|Y|\le 1\). Put the poles at \((-1,0)\) and \((1,0)\).
At a leaf draw the pole segment.

At an internal word set
\[
 r=\frac{1}{2k},\qquad c_i=(4i-2-2k)r\qquad(1\le i\le k).
\]
Use center \(O+c_iQ\) and vectors \(rQ,rP\) for child \(i\).
In the parent coordinates its diamond and poles are
\[
 |X|+|Y-c_i|\le r,\qquad a_i=(0,c_i-r),\qquad b_i=(0,c_i+r).
\]
Successive centers are \(4r\) apart, so the closed diamonds are
pairwise disjoint. Each lies strictly inside the parent because
\(|c_i|+r<1\). Draw every connecting arc as a segment. The links
fill gaps on \(X=0\). The two fans lie on opposite sides of this
line, and segments of a given fan meet only at their common pole.

To check contact with a child, take a fan segment ending on the
middle line at \((0,y)\), disregarding orientation. We have
\(|y|<1\) and \(|y-c_j|\ge r\) for all \(j\). At any other point
on the segment, \(Y=(1-|X|)y\), so
\[
 |X|+|Y-c_j|
 \ge |X|+|y-c_j|-|X||y|
 \ge r+(1-|y|)|X|>r .
\]
The segment therefore touches a child only at its intended pole.
Induction gives a plane drawing. All coordinates are rational, and
multiplication by \((2k)^h\) makes them integral.

\subsection{\texorpdfstring{T\kern0.04em reewidth}{Treewidth}}\label{sec:width}

A tree decomposition of an undirected graph is a tree of bags of
vertices covering all vertices and the endpoints of every edge,
with the bags of each vertex forming a connected subtree. Its width
is the largest bag size minus one. We forget orientations throughout
this subsection.

At a leaf take the single bag \(\{s_w,t_w\}\). At an internal word,
write \((z_1,\ldots,z_{2k})=(a_1,b_1,\ldots,a_k,b_k)\) and take the path
of bags
\[
  \{s_w,t_w,z_j,z_{j+1}\},\qquad 1\le j<2k.
\]
For each \(i\), join a bag containing both child poles in the
decomposition of \(G_{wi}\) to the bag with \(j=2i-1\).
Such a bag exists by construction. Attaching each child by one
edge gives a tree. The parent path covers all connecting arcs,
and the occurrences of each child pole on that path are consecutive.
Both bags at the attachment contain that pole. Every other child
vertex occurs solely in its own subtree. This proves the required
conditions inductively and gives width at most three.

For the matching lower bound, take a word \(w\) with at least two
children and an undirected \(s_w\)-to-\(t_w\) path avoiding their
first two subgraphs. When \(k\ge 3\), use the third child at the
root. When \(h\ge 2\), one may instead take \(w\) to be the first
child of the root and go through the root poles and a sibling.
Inside each of the first two children choose a pole-to-pole path.
The vertices \(s_w,t_w,b_1,a_2\) are branch vertices of a subdivision
of \(K_4\). The outside path joins the first two. The paths through
the children join \(s_w\) to \(b_1\) via \(a_1\) and \(a_2\) to
\(t_w\) via \(b_2\). The remaining three edges are the two fan edges
\(s_wa_2,b_1t_w\) and the link \(b_1a_2\). The six paths have disjoint
interiors. Contracting the subdivision gives a \(K_4\) minor.
Contraction cannot increase treewidth, since one can merge the two
vertex labels in every bag and their subtrees meet. The four subtrees
for a clique meet pairwise and hence have a common bag. Indeed, root
the bag tree and take the deepest among the topmost nodes of these
subtrees. It lies on the path from the top of each other subtree to
a point of intersection, so belongs to all four. Thus the width is
at least three.

In the remaining case \(G_{2,1}\) contains a cycle and has width two.
A path decomposition is given in order by
\[
 \{a_1,s_w,b_1\},\quad \{s_w,b_1,a_2\},\quad
 \{b_1,a_2,t_w\},\quad \{a_2,t_w,b_2\}.
\]

\section{Exact multicut optima}\label{sec:optima}

\subsection{Distances and a matching packing}

\begin{lemma}\label{lem:poles}
For every word \(w\), \(d(s_w,t_w)=1/k\). Every listed demand
has distance exactly one.
\end{lemma}

\begin{proof}
At a leaf the only path is its own arc. At an internal word a
pole-to-pole path must enter some child at \(a_i\) and traverse it
to \(b_i\) before it can leave. This costs at least \(1/k\) by
induction. The two fan arcs let the path use just that child at no
additional length. Interval containment proves equality in the
original graph. A demand path traverses all \(k\) children, and one
can choose a shortest traversal independently in each child.
The links cost zero length, giving distance \(k(1/k)=1\).
\end{proof}

Consequently \(x=\ell\) is feasible in~\eqref{eq:primal} at cost
\(L/k=k^{h-1}\). For each word of depth \(h-1\), give weight one
in~\eqref{eq:dual} to the path through its \(k\) leaf arcs and the
\(k-1\) intervening links. Give every other path weight zero.
These \(k^{h-1}\) paths are arc-disjoint and each arc has price at
least one. Hence the packing is feasible. Explicitly, writing \(P_w\)
for the packed paths, every feasible \(x\) satisfies
\[
  \sum_{e\in A}c_ex_e
  \ge \sum_{|w|=h-1}\sum_{e\in P_w}x_e
  \ge k^{h-1}.
\]
This certifies the exact fractional optimum.

\subsection{Counting surviving leaves}\label{sec:live}

Deleting all leaf arcs meets every demand at price \(L<M\).
No optimal cut can therefore contain a connecting arc. In the rest of
this subsection all connecting arcs survive.

Call a word \emph{live} when its first pole still reaches its last.
A leaf is live exactly when its arc survives. At an internal word the
two relevant reachability tests differ.
\begin{enumerate}
\item The word is live if and only if at least one child is live.
The two fan arcs suffice to use a live child. Conversely, the first
child entered by a pole-to-pole path must be traversed.
\item Its demand remains connected if and only if every child is
live. This is the interval description of demand paths together with
survival of all the links.
\end{enumerate}
By the first test, a word is live precisely when its subtree contains
a surviving leaf. By the second, a feasible cut leaves at most \(k-1\)
live children at any internal word. Every live child has a live
parent. Starting with at most one live root, at most \((k-1)^h\)
leaves survive.

For equality, keep precisely the leaves whose letters all lie in
\(\{1,\ldots,k-1\}\). Every internal word has a last child with no
surviving leaf, so this separates every demand. Equivalently, for a
subtree of height \(j\), let \(D_j\) be the minimum number of leaf
deletions needed to separate all its internal demands. Then
\[
 D_0=0,\qquad D_j=k^{j-1}+(k-1)D_{j-1}\quad(j\ge 1).
\]
One dead child costs all its \(k^{j-1}\) leaves, and each other
child must pay at least \(D_{j-1}\). The construction just given
attains these costs simultaneously. Thus
\[
 \IP=D_h=k^h-(k-1)^h,\qquad
 \frac{\IP}{\LP}=k\bigl[1-(1-1/k)^h\bigr].
\]

\section{The optimal quasipartition loss}\label{sec:loss}

Every valid deletion set separates the listed demands by
Lemma~\ref{lem:poles}. Under~\eqref{eq:marginal} all connecting arcs
have deletion probability zero, so the finitely many such arcs
survive simultaneously almost surely. Section~\ref{sec:live} then
forces at least \(L-(k-1)^h\) leaf deletions almost surely. Taking
expectations gives
\begin{equation}\label{eq:count}
 L-(k-1)^h
 \ \le\ \sum_{e\text{ leaf}}\Pr[e\in F]
 \ \le\ LC/k .
\end{equation}
This lower bound uses only the listed demands and requires no
independence. To attain it, we must also control every other far pair.

\begin{lemma}\label{lem:far}
When all connecting arcs survive, separating the listed demands is
equivalent to validity.
\end{lemma}

\begin{proof}
Only sufficiency needs proof. For every descendant \(z\) of \(w\),
including \(w\) itself, the fans give length-zero paths
\(s_w\leadsto s_z\) and \(t_z\leadsto t_w\). In the original graph,
\(s_w\) can reach every vertex of \(G_w\) within \(1/k\), and every
such vertex can reach \(t_w\) within \(1/k\). Indeed, use these fans
and, if needed, traverse \(G_z\) between its poles at length \(1/k\)
by Lemma~\ref{lem:poles}.

Suppose a path \(x\leadsto y\) survives with \(d(x,y)\ge 1\).
Choose the deepest word \(w\) whose subgraph contains both endpoints.
The preceding bounds and the vertex order exclude either endpoint
being a pole of \(w\). Hence \(x,y\) belong to distinct children
\(i<j\). In the original graph go from \(x\) to \(b_i\), use the
links to traverse the \(j-i-1\) intervening children, and go from
\(a_j\) to \(y\). The first part costs zero when \(x\) is a last
pole, and the last part costs zero when \(y\) is a first pole.
It follows that
\[
 k\,d(x,y)\le
 \ind_{\{x\text{ is a first pole}\}}+(j-i-1)+
 \ind_{\{y\text{ is a last pole}\}}\le k .
\]
Equality forces \(i=1\), \(j=k\), with \(x\) a first pole and \(y\)
a last pole. The intact fan paths \(a_1\leadsto x\) and
\(y\leadsto b_k\) concatenate with the surviving path to reconnect
the demand at \(w\), a contradiction.
\end{proof}

Adding all far pairs as demands cannot lower either optimum.
The same length vector is feasible by definition, and the optimal
leaf cut remains feasible by Lemma~\ref{lem:far}. Thus neither
optimum increases.

\paragraph{A distribution attaining equality.}
Independently at each internal word choose one of its \(k\) children
uniformly. Delete all leaf arcs below each chosen child, including its
own arc if it is a leaf. Keep every connecting arc. Each internal word
has a child with no surviving leaf, so all listed demands are cut and
Lemma~\ref{lem:far} gives validity. A fixed leaf survives precisely
when it avoids the choice at each of its \(h\) ancestors. Hence
\[
 \Pr[e\in F]=1-(1-1/k)^h\qquad(e\text{ a leaf arc}).
\]
Dividing by \(1/k\) attains the lower bound in~\eqref{eq:count}.
This proves Theorem~\ref{thm:main}.

\paragraph{Growth with the number of vertices.}
Set \(h=k\). The function \(e^{-u}-(1-u)\) vanishes at zero and has
nonnegative derivative for \(u\ge 0\). Thus \((1-1/k)^k\le e^{-1}\)
and \(C^*_{k,k}\ge(1-e^{-1})k\). The geometric sum for the order
of the graph gives
\[
  2k^k\le n\le 4k^k,\qquad
  \log n=k\log k+O(1),\qquad \log\log n=\Theta(\log k).
\]
Both the gap and the optimal loss are therefore
\(\Omega(\log n/\log\log n)\).

\section{Length and price variants}\label{sec:variants}

\subsection{Strictly positive lengths}

Keep the graph, demands and prices fixed. There are \(B=(3k-1)I\)
connecting arcs. Increase the length of each from zero to
\(\varepsilon=1/(MB)\), leaving the leaf lengths unchanged.
Write \(\ell'\) for these lengths. Every demand path had length at
least one and uses at least one link, so every demand now has distance
strictly greater than one. Every valid cut still has price at least
\(\IP\). For a distribution of loss \(C\),
\begin{equation}\label{eq:positive}
 k^h-(k-1)^h
 \le \E[c(F)]\le C\sum_e c_e\ell'(e)
 =C\bigl(k^{h-1}+MB\varepsilon\bigr)
 =C\bigl(k^{h-1}+1\bigr).
\end{equation}
This gives the asserted lower bound, at least half of~\eqref{eq:ratio}.
The perturbation concerns the input to the marginal problem.
The path relaxation still optimizes over all feasible length vectors.

\subsection{A common positive length after subdivision}

For the marginal problem let \(q=kMB\). Replace each arc of perturbed
length \(a\) by a private directed path of \(qa\) arcs, each with
length \(1/q\) and the old price. The two possible path sizes are
\(MB\) and \(k\), both integers. Subdivision preserves planarity,
acyclicity, distances between old vertices and the total price times
length. It also preserves the width bound. For a path from \(u\) to
\(v\), attach to a bag containing \(u,v\) a chain of bags containing
\(u\) and the endpoints of each successive path edge, starting from
the \(v\) end.

From any valid cut take the original arcs whose paths were hit.
Their total price is at most that of the cut. These arcs separate
the original demands, since any avoiding path would lift intact.
The same expectation argument as in~\eqref{eq:positive} applies.
The number of new arcs is \(LMB+Bk\), polynomial in \(n\).
This common-length construction uses a subdivided graph.

\subsection{Unit prices}

Return to the original lengths. Replace each connecting arc by \(M\)
parallel directed paths of two arcs, with a fresh middle vertex on
each path. Give all arcs price one and the two new arcs of every path
length zero. The paths can be drawn side by side in a narrow
neighborhood of the old segment, with disjoint angular sectors for
different old segments at common endpoints. Insert each new vertex
between its endpoints in the forward order. The result is simple,
planar and acyclic. Attaching a bag containing the two old endpoints
and the new vertex to a bag containing the endpoints preserves the
width bound.

Every path between old vertices projects to an old path, and every
old path lifts. The original fractional solution therefore gives
the same upper bound. The packed bottom-level paths lift to
arc-disjoint paths, giving the same lower bound. Deleting all leaves
still costs \(L\), and a cut costing at most \(L<M\) cannot destroy
all copies of any connection. Any original path avoiding its leaf
deletions would lift along surviving copies. The integer optimum
is thus unchanged as well. The size increase is polynomial since
only \(MB\) new vertices are needed.

\section{A full north-and-east grid}\label{sec:grid}

Number the vertices of \(G_{k,h}\) from \(0\) to \(n-1\) in the
recursive order of Section~\ref{sec:construction}. Use the full grid
\(\{0,\ldots,n-1\}^2\) with every horizontal arc directed east and
every vertical arc directed north. Each step increases the sum of the
coordinates by one, so this planar graph is acyclic. Place old vertex
\(p\) at \((p,p)\) and copy the demands to the diagonal.

\subsection{Routes and their intersections}

For each old arc \(p\to q\), where \(p<q\), route it in two straight
runs. For a fan arc of the form \(b_i\to t_w\), go east to \((q,p)\)
and then north to \((q,q)\). This route lies below the diagonal
except at its ends. For every other arc go north to \((p,q)\) and
then east to \((q,q)\), staying above the diagonal except at the ends.
Call a step \emph{used} if some route contains it. Routes can share
steps, as in Figure~\ref{fig:grid}.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=0.87cm,y=0.87cm,>=Stealth,baseline=(current bounding box.center)]
  \foreach \i in {0,...,5}{
    \draw[thin,densely dotted] (0,\i) -- (5,\i) (\i,0) -- (\i,5);
  }
  \draw[thick,->] (0,0) -- (0,1);
  \draw[thick,->] (0,1) -- (1,1);
  \draw[thick,->] (0,1) -- (0,3) -- (2,3);
  \draw[thick,->] (1,1) -- (1,2) -- (2,2);
  \draw[thick,->] (2,2) -- (2,3);
  \draw[thick,->] (2,3) -- (3,3);
  \draw[thick,->] (3,3) -- (3,4) -- (4,4);
  \draw[thick,->] (2,2) -- (5,2) -- (5,4);
  \draw[thick,->] (4,4) -- (5,4);
  \draw[thick,->] (5,4) -- (5,5);
  \foreach \i in {0,...,5}{
    \fill (\i,\i) circle[radius=1.35pt];
    \node[below right,inner sep=2pt] at (\i,\i) {\(\i\)};
  }
\end{tikzpicture}
\hspace{1.8cm}
\begin{tikzpicture}[x=0.87cm,y=0.87cm,>=Stealth,baseline=(current bounding box.center)]
  \draw[densely dotted] (0,0) -- (5,5);
  \draw[thick,->] (0,0) -- (0,3) -- (2,3);
  \draw[->] (2,3) -- (3,3);
  \draw[->] (2,2) -- (2,3);
  \draw[thick,->] (2,3) -- (2,5) -- (5,5);
  \fill (2,3) circle[radius=1.35pt];
  \node[above left,inner sep=3pt] at (2,3) {\((x,y)\)};
  \foreach \i/\lab in {0/s,2/x,3/y,5/r}{
    \fill (\i,\i) circle[radius=1.35pt];
    \node[below right,inner sep=2pt] at (\i,\i) {\(\lab\)};
  }
\end{tikzpicture}
\caption{Left, the routes for \(G_{2,1}\) on the full grid. Dotted
steps are unused. Right, an east-to-north turn above the diagonal
would require two routes with \(s<x<y<r\).}
\label{fig:grid}
\end{figure}

On each side separately, the index intervals \([p,q]\) of the routes
do not strictly interlace. At a given word, fan intervals on the same
side share an endpoint. The lists of incomparable words are disjoint.
A fan interval at an ancestor contains a child list completely, misses
it completely or meets it only at an endpoint. This covers pairs of
fan intervals at comparable words. Leaf arcs and links join consecutive
indices, so their intervals cannot interlace any other interval.

\begin{lemma}\label{lem:projection}
Every path of used steps between old vertices splits at its visits
to the diagonal into routes of actual old arcs.
\end{lemma}

\begin{proof}
Consider the portion between consecutive diagonal visits. If above
the diagonal, it starts at some \((p,p)\) and first goes north.
After turning east it cannot turn north again at an interior point
\((x,y)\). The horizontal incoming step would belong to a route
\([s,y]\) with \(s<x\), and the vertical outgoing step to a route
\([x,r]\) with \(r>y\). Then \(s<x<y<r\), a forbidden interlacing.

There is therefore exactly one turn, say at \((p,q)\).
The incoming step belongs to a route \([p,r]\) with \(r\ge q\),
and the outgoing step to a route \([s,q]\) with \(s\le p\).
If both inequalities were strict we would have \(s<p<q<r\).
Thus one of these routes is \([p,q]\), and the entire portion
coincides with it. Reflection in the diagonal gives the same
argument below. Concatenating the resulting arcs proves the claim.
\end{proof}

\subsection{Prices, lengths and exact optima}

Each leaf route has two steps. Neither is shared, because the first
pole of a leaf has only one outgoing arc and the last pole only one
incoming arc. Give the \emph{first} step of each leaf route price
one and length \(1/k\). Call this step designated. Give every other
used step price \(M\) and length zero. Give every unused step price
zero and length one. Thus every grid step is present. The placement
of the length on the first step will also control paths with endpoints
off the diagonal.

A demand path containing an unused step already has length at least
one. Every other demand path projects by Lemma~\ref{lem:projection}
to an old path of the same length. This proves feasibility at cost
\(L/k\). The bottom demand paths of Section~\ref{sec:optima} lift
inside disjoint coordinate squares, one for each bottom word's
interval. Their unit weights still respect all prices and certify
the same optimum.

In the integer problem delete all unused steps for free. The old
optimal leaf cut lifts by deleting the designated steps of its cut
leaves. By projection this separates all demands at the old price.
Conversely, an optimum costs less than \(M\), so it can remove only
unused steps and designated steps. Any old path avoiding the
corresponding leaf deletions lifts through surviving steps. Thus
these leaf deletions form an old multicut, and the integer optimum
is unchanged.

\subsection{All grid endpoints and positive lengths}

Every valid grid deletion has price at least \(\IP\), so taking
expectations gives \(C\ge\IP/(L/k)=\loss\). To attain equality,
delete all unused steps and sample the leaf cut of Section~\ref{sec:loss},
deleting just the corresponding designated steps among used steps.
Since \(\loss\ge 1\), the unused steps satisfy the marginal bound.
The other marginals follow from the leaf distribution.

We verify validity also for endpoints away from the diagonal.
Consider a surviving path from \(x\) to \(y\). A used step of
positive length always starts on the diagonal. If there is no
diagonal visit, the path has length zero. Otherwise let \(u,v\) be
the old vertices at the first and last such visits. The prefix to
\(u\) has length zero. The part from \(u\) to \(v\) projects to a
surviving old path. By Lemma~\ref{lem:far} the original old distance
from \(u\) to \(v\) is less than one. If the suffix from \(v\) has
length zero, lifting a shortest old path between them and using the
prefix and suffix proves that the original grid distance is less
than one.

The only remaining case is that the suffix starts with the
designated step of a leaf \(v\to v+1\). At its bend the only used
outgoing step leads to \((v+1,v+1)\). Indeed, continuing north
would require another arc out of \(v\). Hence \(y\) is the bend.
The leaf survives, so \(u\) still reaches \(v+1\) in the old graph.
Its original distance to \(v+1\) is less than one. Every old path
from \(u\) to \(v+1\) must end with this leaf arc, the unique incoming
arc. Lift a shortest such path and stop at the bend. Together with
the zero-length prefix this again gives original grid distance less
than one. This proves the exact loss.

Finally let \(B_{\mathrm{grid}}\) count the used steps of length zero.
Give each of them length \(1/(M B_{\mathrm{grid}})\). All lengths
are now positive. Every used-only demand path includes a zero-length
step before perturbation, since it traverses complete routes. A
demand path using an unused step has at least one other step because
its distinct endpoints lie on the diagonal. Thus all demand distances
now exceed one. The price times length increases by exactly one in
total, so~\eqref{eq:positive} applies to the grid as well. Its order
is \(N=n^2\), with \(\log N=2\log n\) and
\(\log\log N=\log\log n+O(1)\). This proves Theorem~\ref{thm:grid}
and the asserted growth in the number of grid vertices.

\section{How large a gap can the recursive family give?}\label{sec:entropy}

The preceding construction uses one branching factor and one positive
leaf length. We now vary the tree, the prices, the leaf lengths and
the link lengths. There is a sharp bound for this larger family under
the hypothesis that all fans have length zero.

Take any finite rooted ordered tree and use the two poles and arcs of
Section~\ref{sec:construction} at each node, replacing \(k\) locally by
its number of children. A leaf has its single pole arc. The recursive
order, plane drawing and width-three upper bound still apply, since
each construction uses only the children of the current node. At
a node with one child the same drawing and bag construction work
with local branching factor one. Use arbitrary nonnegative prices
and normalized lengths, subject only to the fan condition. Validity
still concerns all far pairs. After the initial cutoff in the proof
below, a leaf contributes to the price estimate only at nonheavy
branches. The logarithms of successive volume ratios telescope.

\begin{theorem}\label{thm:entropy}
Among these graphs of order at most \(N\) with zero-length fans,
the supremum of the optimal loss is
\begin{equation}\label{eq:sharp}
 (1+o(1))\frac{\log N}{\log\log N}\qquad (N\to\infty).
\end{equation}
The same asymptotic holds for the supremum of positive-denominator
path-LP gaps on these graphs over instances admitting an optimal
length vector that vanishes on the fans.
\end{theorem}

\subsection{The leading constant in the lower bound}

For the complete tree put \(R=k[1-(1-1/k)^h]\). A union bound on
the ancestor choices gives \(R\le\min\{k,h\}\). For \(R>1\) this
implies \(R\log R\le h\log k\le\log n\). To see how close to this
bound one can get for each large budget \(N\), put \(x=\log N\) and
choose
\[
 k=\lceil x\rceil,\qquad
 h=\left\lfloor\frac{\log(N/4)}{\log k}\right\rfloor .
\]
Then \(n\le 4k^h\le N\), \(h\sim x/\log x\), and \(h/k\to 0\).
For one leaf, sum the probabilities that its \(h\) ancestors select
its branch and subtract the sum of pairwise intersection probabilities.
This bounds the probability of at least one selection from below,
since an outcome counted \(j\) times contributes \(j-\binom j2\le 1\)
when \(j\ge 1\). Independence and multiplication by \(k\) give
\[
 h-\binom h2/k\le R\le h .
\]
This proves the lower estimate in~\eqref{eq:sharp} for both quantities
by Theorem~\ref{thm:main}. For the unrestricted planar and treewidth-three
classes one can pad to exactly \(N\) vertices by adding isolated
vertices, without changing either optimum or the least loss.

\subsection{An entropy estimate for nonuniform lengths}

\begin{lemma}\label{lem:entropy}
Suppose the tree has \(m\ge 1\) leaves. For a real \(g>1\) and an
integer \(b\ge 2\) with \(b+2<g\), put \(T=1-(b+2)/g\). Then the
optimal loss is at most
\begin{equation}\label{eq:entropy}
 \max\left\{g,\ \frac1T,\ \frac{\log m}{T\log b}\right\}.
\end{equation}
\end{lemma}

\begin{proof}
Fix arbitrary prices \(c_e\ge 0\) and call \(c_e\ell(e)\) the volume
of arc \(e\). We prove a price estimate and then apply
Proposition~\ref{prop:separation}. First delete all leaf arcs of length
at least \(1/g\). Their total price is at most \(g\) times their total
volume. For each node \(w\) let \(V_w\) be the volume of all remaining
leaves in its subtree, including its own leaf arc when applicable.
At an internal node write \(V_i\) for the volume of child \(i\).
Let \(m_i\) and \(C_i\) be the minimum length and total price of the
remaining leaves there, setting both to zero for an empty collection.
Then \(m_i C_i\le V_i\). Keep all these statistics fixed through
the following deletions.

Call child \(i\) heavy if \(V_i>V_w/b\). There are fewer than \(b\)
heavy children. At \(w\), form consecutive half-open intervals on a
line, alternating children and links in their order. Give a nonheavy
child width \(m_i\), a heavy child width zero, and a link width equal
to its length. Place marks at a uniform translate of \(T\mathbb Z\).
For a marked child interval remove all its remaining leaves. For a
marked link interval remove the link. Do this at every internal node,
taking the union of the deletions. A single random shift can be used
throughout.

\paragraph{Validity.}
Consider a surviving path and the smallest subtree \(w\) containing
both endpoints. A surviving traversal between the poles of any
subtree must contain a surviving leaf. Conversely, its two poles
can be joined using the fans and just one such leaf at cost \(<1/g\).
More generally, suppose a path runs from a first pole inside a
subtree to its outer last pole. Before leaving the starting pole's
own subtree it must traverse that subtree, and hence a surviving
leaf is available there. Use that leaf and then the upward fans.
Starting at a last pole requires only upward fans. Reversing these
arguments gives the bound from an outer first pole to an internal
endpoint. Thus a path with an endpoint at a pole of \(w\) already
has original endpoint distance less than one, including when \(w\)
is a leaf.

Otherwise the endpoints lie in different children \(i<j\). The
initial piece to \(b_i\) and the final piece from \(a_j\) cost less
than \(2/g\) together after the preceding replacements. Each strictly
intermediate child \(q\) has a surviving leaf and can be traversed
in the original graph at cost at most its fixed \(m_q\), since the
fans have length zero. This witness may use a leaf deleted after the
initial cutoff. All intervening links survive. The consecutive
intervals from the link after \(i\) through the link before \(j\)
contain no mark. A marked link would be absent and a marked child
would have lost all its leaves. The total interval width is at most
\(T\). The omitted heavy children contribute at most \(b/g\).
Consequently the original distance is strictly less than
\(2/g+T+b/g=1\).

\paragraph{Price.}
An interval of width \(s\) is marked with probability at most \(s/T\).
The expected price of link deletions is therefore at most the total
link volume divided by \(T\). Counting a leaf more than once can only
increase the estimate. Summing over internal nodes \(w\), the
expected additional leaf price is at most
\begin{equation}\label{eq:charge}
 \frac1T\sum_w\sum_{i\ \mathrm{nonheavy}} m_i C_i
 \le \frac{1}{T\log b}
       \sum_w\sum_{i:V_i>0}V_i\log(V_w/V_i).
\end{equation}
Indeed \(m_i C_i\le V_i\), and a nonheavy child of positive volume
has \(V_w/V_i\ge b\). Each remaining leaf \(a\) of positive volume
\(v_a\) contributes \(v_a\log(V_{\mathrm{root}}/v_a)\) to the last
double sum in~\eqref{eq:charge} by telescoping along its path to
the root. If \(V_{\mathrm{root}}>0\), write
\(p_a=v_a/V_{\mathrm{root}}\) for the positive shares. Concavity of the
logarithm gives
\[
 \sum_a p_a\log(1/p_a)\le \log\left(\sum_a p_a(1/p_a)\right)\le\log m ,
\]
where the sums count each positive-volume leaf once. For \(V_{\mathrm{root}}=0\)
the double sum is zero. The initially deleted leaves, the remaining
leaves and the links account for disjoint volumes. Together their
expected price is bounded by~\eqref{eq:entropy} times the full volume.
Some valid cut attains at most this price for each price vector.
Proposition~\ref{prop:separation} gives one distribution satisfying
the bound on every marginal.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:entropy}]
For large \(N\) put \(x=\log N\), \(g=x/(\log x)^2\) and
\(b=\lfloor g/\log x\rfloor\). Then \(b\ge 2\) and \(b+2<g\)
eventually, \(T\to 1\), \(\log b\sim\log x\), and
\(g=o(x/\log x)\). Since \(m\le N\), Lemma~\ref{lem:entropy}
gives the matching upper estimate. Apply that estimate to an optimal
LP vector vanishing on the fans to obtain the gap bound. A merely
feasible vector with zero-length fans gives a bound relative to its
own price. The lower-bound vector of Theorem~\ref{thm:main} is optimal.
\end{proof}

\subsection{Bounded branching and the limits of the estimate}

If every internal node has at most \(k\) children, the loss is at most
\(k+1\), independently of height. Delete every leaf arc of length at
least \(1/(k+1)\). In each block line up only its links by length and
place uniformly shifted marks spaced \(1/(k+1)\) apart. Delete the
marked links. This gives marginals at most \(k+1\) times arc length.
In the smallest common subtree of the endpoints of a surviving path,
the uncut links it uses at that node span at most \(1/(k+1)\).
There are at most \(k\) child pieces, each replaceable at cost strictly
less than \(1/(k+1)\) as above. The outer-pole cases require at most
one leaf. If all links also have length zero, use leaf cutoff \(1/k\)
and leave all links intact. The resulting bound \(k\) is sharp as
a supremum by~\eqref{eq:ratio} with fixed \(k\ge 2\) and \(h\to\infty\).

The fan condition is essential to the replacement argument. In a
two-child block let the first entrance and second exit have length
zero and the other entrance and exit length one. Let both leaf lengths
be \(1/3\) and the link length zero. A pole traversal through both
children costs \(2/3\), whereas one using a single child costs \(4/3\).
Treewidth three alone gives no such one-leaf replacement.

There is also a difficulty with imposing demands on consecutive
blocks at many scales. In a complete binary tree add zero-length
links between the last pole of each block and the first pole of the
next block at every fixed depth. Give leaf arcs length \(1/k\) for
\(k=2^q\ge 4\) and all fans length zero. In a subtree of \(k\)
leaves, demand separation from the first leaf's entrance to the last
leaf's exit. Traverse the first leaf, climb the exit fans to the last
pole of the left half, cross the link to the right half, descend to
the last leaf and traverse it. The distance is at most \(2/k<1\).
Thus these lengths fail the path constraint for that demand.

\section{Finite verification}\label{sec:verification}

The proofs above are independent of computation. The accompanying
\texttt{verify.py} uses the Python standard library and exact arithmetic.
It first checks the local program and the locked material in
\texttt{main.tex}. From the directory containing both files, run
\begin{center}
  \texttt{python3 -I -B -W error verify.py}
\end{center}
Table~\ref{tab:checks} gives the recursive and routed examples.
The code also checks two cycles and two equal-length grids, whose
optima are derived in Appendix~\ref{app:controls}.

\begin{table}[tbp]
\centering
\caption{Finite instances checked by the verifier. The demand counts
refer to the listed pairs before enlargement to all far pairs.}
\label{tab:checks}
\smallskip
\begin{tabular}{@{}lrrrrr@{}}
\hline
Graph & Vertices & Arcs & Demands & \(\LP\) & \(\IP\)\\
\hline
\(G_{2,2}\) & 14 & 19 & 3 & 2 & 3\\
\(G_{3,2}\) & 26 & 41 & 4 & 3 & 5\\
\(G_{2,4}\) & 62 & 91 & 15 & 8 & 15\\
\(G_{3,3}\) & 80 & 131 & 13 & 9 & 19\\
\(G_{4,4}\) & 682 & 1191 & 85 & 64 & 175\\
\(G_{5,5}\) & 7812 & 14059 & 781 & 625 & 2101\\
\hline
Grid for \(G_{3,2}\) & 676 & 1300 & 4 & 3 & 5\\
Grid for \(G_{3,3}\) & 6400 & 12640 & 13 & 9 & 19\\
\hline
\end{tabular}
\end{table}

\paragraph{Geometry and linear programs.}
The script tests the integer coordinates for coincident vertices,
overlap and nonincident segment contact. It scales rational lengths
to integers and checks primal feasibility by shortest paths from
each demand source. For the packing it checks the endpoints,
continuity and simplicity of each path, its nonnegative weight and
the total load against every arc price. Summing the weighted path
inequalities certifies the optimum when the rational primal and
packing values agree.

\paragraph{An independent integer computation.}
On a directed acyclic graph, process vertices in topological order.
For each unprocessed vertex store the bits of the demands whose
sources already reach it by paths with processed tails. At the current
vertex insert the bits of demands starting there and reject the state
if a demand ending there has its bit present. For each outgoing arc
either transmit the bits to its head or pay the arc price and transmit
nothing. One can delete all free arcs and discard bits transmitted
to a vertex later than their target.

Every continuation depends only on the stored reachability
information. Induction over the order therefore allows equal states
to be merged at their least price without losing an optimum.
If deletion and retention give the same information, retention
dominates by nonnegativity. Costs above a separately checked feasible
upper bound may also be discarded. This dynamic program uses no
live-child recurrence. Direct enumeration cross-checks the smaller
examples and solves the directed cycles.

\paragraph{Enlarged demand lists.}
For \(G_{2,2}\) and \(G_{3,2}\), a separate shortest-path pass in
topological order from each vertex finds 11 and 19 reachable far
pairs, respectively. The script certifies both optima again for these
pairs and compares feasibility under the two demand lists for every
subset of leaf arcs. It finds 4 and 27 minimum leaf cuts, respectively.
Counting deletions under the uniform distribution on these cuts gives
the exact marginal losses \(3/2\) and \(5/3\).

\paragraph{\texorpdfstring{T\kern0.04em reewidth}{Treewidth} certificates.}
For each of the six recursive graphs the script checks vertex and
edge coverage by bags, connectivity of each vertex's occurrences
in the bag tree, and a subdivision of \(K_4\) with pairwise disjoint
path interiors avoiding all branch vertices. It also checks a
width-two decomposition and a subdivided triangle for \(G_{2,1}\).

\paragraph{Thresholds and ordered demands.}
All probabilities are integrated by splitting bins at every decision
point and using the constant outcome in each open subinterval.
The code tests \(1{,}410\) interval inequalities and enumerates joint
label laws on \(85{,}360\) pairs of monotone profiles. These include
zero slack and positive inversions with a bound strictly below one.
For profiles of length \(m=7\) the test retains only pairs with
one-sided slack at most \(10^{-7}\).
Separate tests check every cut outcome for the triangular demands
with \(k=1\) and \(k=4\), the latter with a repeated source. Another
test combines both orientations on a short path containing a
zero-length step.

\paragraph{Layers and separators.}
The code enumerates all layer histories on a directed cycle, a chain,
two oppositely oriented fans over a chain and a cyclic square grid.
For each history it constructs the trees and searches exhaustively
for root paths that leave at most half the active vertices in each
component of the entire remaining window, including inactive vertices
when testing connectivity. This checks balance independently of the
face argument. The program integrates the resulting arc marginals
and checks that no directed simple path with far endpoints can
survive. It suffices to reject a prefix once its endpoints are far,
since every extension contains that prefix. In both fans the layers
leave a far path intact, so the
separator tests alone must disconnect it. The cyclic grid has no
reachable far pair and tests structure and marginals only.

\paragraph{Nonuniform lengths.}
On an irregular tree with \(44\) vertices the program checks all
\(142\) reachable far pairs in each of \(26\) shift intervals. The
expected price is \(533/50\), within the computed bound \(292/25\).
This calculation tests the price estimate before the convex-hull
step. The universal bounds, the plane separator and the asymptotic
statements follow from the proofs above.

\section{Remaining questions}

For planar digraphs the ratio between the upper and lower estimates
is \(O((\log\log n)^2)\). Can the planar upper bound be reduced to
\(O(\log n)\)? At treewidth three the remaining factor is
\(O(\log\log n)\). Theorem~\ref{thm:entropy} limits what varying
the recursive tree and its lengths can achieve with zero-length fans.
It leaves open the exact growth at treewidth three.

For directed skew multicut, let \(\mathrm{gap}_{\rm skew}(k)\) be
the supremum of \(\IP/\LP\) over instances of~\eqref{eq:skew}
with \(\LP>0\) on arbitrary digraphs. Lupini's lower
bound~\cite[Theorem~1.1 and \S 2]{Lupini}, already valid with
unit arc costs, and Theorem~\ref{thm:skew} give, for some
absolute \(c>0\) and all sufficiently large \(k\),
\[
 c\log_2^* k \le \mathrm{gap}_{\rm skew}(k)
 \le 12\left\lceil\log_2\bigl(\lceil\log_2(k+1)\rceil+1\bigr)\right\rceil .
\]
Here \(\log_2^* k\) counts iterations of the binary logarithm
until the value is at most one. What is the asymptotic order
of \(\mathrm{gap}_{\rm skew}(k)\)?

\section*{Formalization}
A companion Lean~4 library (Lean~4.35.0 and Mathlib, independently replayed by \texttt{leanchecker}, exported with \texttt{lean4export}, and checked by stock \texttt{nanoda\_bin} under the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) formalizes all nineteen numbered results of this paper: Theorems~\ref{thm:planar} and~\ref{thm:skew}, Theorems~\ref{thm:main}, \ref{thm:grid}, and~\ref{thm:entropy}, the treewidth-threshold corollary following Theorem~\ref{thm:grid}, Propositions~\ref{prop:separation} and~\ref{prop:tw}, and Lemmas~\ref{lem:law}--\ref{lem:path}, \ref{lem:layers}--\ref{lem:treepaths}, \ref{lem:plane}, \ref{lem:poles}, \ref{lem:far}, \ref{lem:projection}, and~\ref{lem:entropy}.

Three modeling conventions in the Lean library merit explicit note. First, the planar upper bounds (Theorem~\ref{thm:planar} and Lemma~\ref{lem:plane}) represent planarity combinatorially as a subgraph of a closed spherical triangulation (\texttt{Sphere.Plane}), whereas the recursive lower-bound family of Theorem~\ref{thm:main} constructs explicit continuous simple-arc drawings in the real plane (\texttt{Net.Drawing}, via \texttt{Regular.geometry}) and Theorem~\ref{thm:grid} transfers its optima directly to the north-and-east grid (\texttt{Square.full}, \texttt{Square.inGrid}, and \texttt{Square.gridOptima}) without constructing a separate continuous grid drawing; the library does not formalize a general conversion theorem between arbitrary continuous drawings and triangulations. Second, tree decompositions for the recursive family are built via grafting (\texttt{Branch.AtMost}) while the general upper bounds and threshold dichotomy use ancestor-ordered decompositions (\texttt{Net.Width}), linked for the recursive lower-bound family at \(r\ge 3\) by the explicit transfer theorem \texttt{Regular.width}. Third, arbitrary ordered trees with zero-length fans (Theorem~\ref{thm:entropy} and Lemma~\ref{lem:entropy}) are represented by active pole-and-arc layouts over word indices (\texttt{Fork.Pole} and \texttt{Fork.Layout}). The finite verification script \texttt{verify.py} supplies complementary numerical examples and is not a premise of any Lean theorem; full declaration mappings and reproduction commands appear in the release documentation.

\section*{AI disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\appendix

\section{A local condition for deleting ball boundaries}\label{app:balls}

The lower bound in Section~\ref{sec:loss} applies to every distribution.
Here we examine a more restrictive way to produce a distribution.
It explains the role of nonuniform lengths on the grid and gives a
second planar example where local choices are expensive even though
a global distribution has constant loss.

\subsection{Charging the arcs incident to centers}

Let \(H\) be the current induced graph used for accounting. At each
center \(u\) take closed balls
\[
 B^-_u=\{v:d_H(v,u)\le r^-_u\},\qquad
 B^+_u=\{v:d_H(u,v)\le r^+_u\},
 \qquad 0\le r^\pm_u<1/2.
\]
For a nonempty set \(U\) of centers let \(A_H(U)\) be the union,
over \(u\in U\), of the arcs entering \(B^-_u\) and those leaving
\(B^+_u\). Let \(J_H(U)\) be the set of arcs incident to at least
one center, counting each arc once. Consider the condition
\begin{equation}\label{eq:local}
 c(A_H(U))\le C\sum_{e\in J_H(U)}c_e\ell(e).
\end{equation}

Suppose we can choose centers and radii satisfying~\eqref{eq:local}
in every nonempty induced graph. Start with \(H=G\), add \(A_H(U)\)
to a running union \(F\), and replace \(H\) by \(H-U\). The actual
deletion set consists only of the marked boundary arcs. At least
one vertex leaves the accounting graph at each step. Each original
arc is charged exactly when its first endpoint is removed, so summing
\eqref{eq:local} gives~\eqref{eq:price}.

Take any surviving path from \(x\) to \(y\). At the first step whose
center set meets the path, the whole path still lies in \(H\).
Choose a center \(u\) on it at that step. The prefix cannot enter
\(B^-_u\) from outside and the suffix cannot leave \(B^+_u\), because
the relevant boundary arcs belong to \(F\). Since \(u\) belongs to
both balls,
\[
 d_G(x,y)\le d_H(x,u)+d_H(u,y)\le r^-_u+r^+_u<1.
\]
The same argument applies to walks with repeated vertices. An arc
\(a\to b\) of length zero has
\(d_H(u,b)\le d_H(u,a)\) and \(d_H(a,u)\le d_H(b,u)\), precluding
both boundary crossings. Contracting such an arc could introduce a
spurious reverse path.

If the local condition holds for every price vector, Proposition~\ref{prop:separation}
gives a global distribution. For the prices of \(G_{k,h}\) and any
\(C<\loss\), the argument also shows that any maximal sequence of available
steps satisfying~\eqref{eq:local} must eventually reach a nonempty
induced graph admitting no such step. Otherwise the resulting multicut
would cost less than \(\IP\).

\subsection{Coupled radii along a shortest path}

Put \(b=1/2\), take a uniform shift \(\theta\in[0,b)\), and place
marks at \(\theta+b\mathbb Z\). For a directed shortest path
\(v_0,\ldots,v_m\) let \(p_i\) be the prefix length at \(v_i\).
Use the distance from \(p_i\) to the next mark on the right as
the out-radius and to the previous mark on the left as the in-radius.
At a mark take both radii zero. Each radius is uniform on \([0,b)\)
up to the finitely many exceptional shifts placing a mark at a
prefix.

For \(i\le j\), \(d(v_i,v_j)=p_j-p_i\), since a shorter subpath
would shorten the whole path after removing any nonnegative-length
cycles. If \(v_j\to v_{j+1}\) leaves an out-ball centered at
\(v_i\) with \(i\le j\), its prefix interval crosses a mark. The
same holds for entry into an in-ball with \(i\ge j+1\).
Projecting that interval modulo \(b\) bounds the probability of
either event over all such centers by
\[
  \min\{1,(p_{j+1}-p_j)/b\}.
\]
In an acyclic graph the other index orders would require a backward
path in the topological order.

For an arbitrary arc \(a\to a'\), one center's out-ball cuts it only
for radii in \([d(u,a),d(u,a'))\). This interval has length at most
\(\ell(a,a')\) by the triangle inequality if the tail is reachable,
and otherwise the event is empty. For an in-ball the analogous
interval is \([d(a',u),d(a,u))\). These intervals can occupy
different parts of the range for different centers.

Indeed, take a zero-length path \(v_0,\ldots,v_{m-1}\), add
\(v_i\to x\) of length \(ib/m\) for each \(i\), and add \(x\to y\)
of length \(b/m\). The path on a line, a fan to \(x\) and a pendant
arc give a planar acyclic drawing. All prefix lengths vanish, so
all out-radii coincide. The distances from \(v_i\) to \(x,y\)
are \(ib/m,(i+1)b/m\), since continuing along the path can only
increase the fan length. The intervals for \(x\to y\) tile \([0,b)\).
This arc is therefore deleted with probability one under the coupling,
even though every finite distance is at most \(b\) and deleting
nothing is valid.

\section{Cycles and grids with a potential}\label{app:controls}

\paragraph{Directed cycles.}
Consider a consistently directed cycle on at least two distinct vertices,
with circumference \(T\) and arbitrary nonnegative lengths.
If \(T<1/2\), use all vertices as centers and take both radii equal
to \(T\). Every ball contains the cycle, so all boundaries are empty.
For \(T\ge 1/2\) take
\[
 q=\lfloor 2T\rfloor+1,\qquad s=T/q<1/2.
\]
Rotate the \(q\) equally spaced marks uniformly in \([0,s)\),
discarding the finitely many shifts that put a mark at a vertex.
This leaves the law unchanged. At every vertex use the distances
to the next and previous marks as out- and in-radii.
Measure arc intervals along the traversal, so a single positive
arc of length \(T\) spans the whole circle.
An arc containing a mark in its directed length interval leaves
the out-ball of its tail, since the arc is the unique simple path
from its tail to its head. Along an unmarked arc a trip within
an out-radius extends to the head before the next mark.
The reverse argument applies to an in-ball. Hence the union
of the boundaries is exactly the set of marked arcs. Thus each
arc is cut with probability at most
\(\ell(e)/s\le 4\ell(e)\), since \(q\le 2T+1\le 4T\).
A zero-length arc crosses no mark. Taking expectations gives a
choice satisfying~\eqref{eq:local} with \(C=4\).

For a finite test let a directed \(m\)-cycle have unit prices and
demands \((i,i+k\bmod m)\) for every \(i\), where \(1\le k<m\).
Each of the \(m\) path constraints uses \(k\) arcs and each arc
appears \(k\) times. Summing gives the LP value \(m/k\), attained
by assigning \(1/k\) to every arc. Rounding the lower bound up
gives \(\lceil m/k\rceil\), attained by deleting the arcs of
indices \(0,k,2k,\ldots<m\). The successive cyclic gaps are at
most \(k\), so every demand path is hit.

\paragraph{A potential on the vertices.}
Suppose \(\ell(u,v)=p(v)-p(u)\ge 0\) on every arc. All path lengths
telescope. Use the shifted marks of spacing \(1/2\) with coordinate
\(p\) at every vertex. If an out-ball contains the tail of an arc,
its head is reachable from that center, and the center distances
differ by exactly the arc length. Leaving the ball therefore
requires a mark between the endpoint coordinates. The same
reasoning in reverse applies to entering an in-ball. The probability
of either event over all centers is at most \(2\ell(e)\), so the
expected union price is at most \(2\sum_e c_e\ell(e)\). Some shift
satisfies~\eqref{eq:local} with \(U=V\) and \(C=2\).

For example, on a north-and-east grid with all lengths \(1/k\),
use \(p(i,j)=(i+j)/k\). On \(\{0,\ldots,k\}^2\) with unit prices
and all reachable far pairs as demands, both optima equal
\(2(k+1)\). The \(k+1\) rows and \(k+1\) columns are arc-disjoint
demand paths. Uniform lengths attain their packing bound. For an
integer solution delete every arc whose tail rank \(i+j\) is zero
modulo \(k\). This hits every path of at least \(k\) steps and
takes exactly one arc from each row and each column. This explains
why the equal-length test instances differ from the nonuniform grids
of Section~\ref{sec:grid}.

\section{A planar obstruction to the first local step}\label{app:cylinder}

The following example separates the cost of~\eqref{eq:local} from
the optimal global loss. Let \(K\ge 2\) be a power of two. Use the
bidirected cylindrical grid
\[
 (\mathbb Z/4K\mathbb Z)\times\{0,1,\ldots,2K\}
\]
with nearest-neighbor arcs in both directions, each of price one
and length \(1/(2K)\). Draw the rows as concentric cycles with radial
connections between like columns. Distance in steps is circular column
distance plus absolute row difference. Every step changes only one
coordinate by one, and moving along the two coordinates in succession
attains this lower bound.

\paragraph{A global distribution.}
Split the columns into consecutive blocks of \(K\) with a uniform
random offset modulo \(K\). Independently split the rows on the
integer line in the same way, clipping to the available rows.
Delete both directions across block boundaries. Each arc is deleted
with probability \(1/K=2\ell(e)\). Within a block the original
distance is at most \(2(K-1)/(2K)<1\). Thus loss two suffices.

\paragraph{The boundary cost.}
Fix any nonempty \(U\) and any allowed radii. Write \(A=A_G(U)\).
We prove
\begin{equation}\label{eq:cylinder}
 |U|\le 180\sqrt K\,|A|.
\end{equation}
Only the arcs leaving out-balls are needed.
At a center \((a,b)\) put \(r=\lfloor 2K r^+_{(a,b)}\rfloor\), so
\(0\le r\le K-1\). Choose \(\sigma=1\) for \(b\le K\) and
\(\sigma=-1\) otherwise. At least \(K\) vertical steps are available
in that direction. For each \(j=0,\ldots,r\) the two arcs
\[
 (a\pm j,b+\sigma(r-j))\ \longrightarrow\
 (a\pm j,b+\sigma(r-j+1))
\]
belong to \(A\). Their tail and head distances are \(r\) and \(r+1\)
steps. Circular distance is unambiguous since \(j<K\).
The two runs, one per sign, each contain \(r+1\) distinct arcs and
share the arc for \(j=0\).

Group centers by the power of two \(t\) for which \(t\le r+1<2t\).
At this scale split columns and rows into blocks of \(t\) starting
at zero, truncating the last row block if necessary. Group further
by the resulting \(t\)-by-\(t\) box of the center and by \(\sigma\).
For one group let \(m\) count centers and \(B\) count distinct arcs
in their displayed runs. Certainly \(m\le t^2\).

For a plus run the tails \((x,y)\) satisfy
\(y+\sigma x=b+\sigma r+\sigma a\) modulo \(4K\). For a minus run
they satisfy \(y-\sigma x=b+\sigma r-\sigma a\) modulo \(4K\).
Within either sign, different residues give disjoint runs, each
containing at least \(t\) arcs. At most \(B/t\) residues are available
for each sign. For a fixed ordered pair of residues their difference
determines \(2\sigma a\) modulo \(4K\), allowing at most two columns.
For each column there are at most \(t\) possible values of \(r\).
One residue then fixes \(b\) modulo \(4K\), hence uniquely in the
available row range if possible. Taking the geometric mean of the
two bounds gives
\[
 m\le\min\{t^2,2t(B/t)^2\}\le\sqrt{2t}\,B.
\]

At this scale a fixed vertical arc determines \(\sigma\), and each
center using it is within \(2t\) of its tail in both coordinates.
Such an interval meets at most six blocks of width \(t\) on either
axis. On the integer line it has at most \(4t+1\) positions, and
projection to the circle cannot increase the count because \(t\)
divides \(4K\). Thus the sum of \(B\) over groups at this scale is
at most \(36|A|\). Summing over powers of two through \(K\) gives
\[
 |U|\le 36|A|\sum_t\sqrt{2t}
 \le \frac{36\sqrt 2}{1-1/\sqrt 2}\sqrt K\,|A|
 <180\sqrt K\,|A|,
\]
which proves~\eqref{eq:cylinder}. At most eight directed arcs are
incident to each center, so the sum on the right of~\eqref{eq:local}
before multiplication by \(C\) is at most \(8|U|/(2K)\).
Consequently~\eqref{eq:local} forces \(C\ge\sqrt K/720\) already
at the first step, even when the centers and radii depend on the
prices.

The cylinder supplies both complete runs even at the extreme rows.
Ordinary square corners can truncate one of them. The global lower
bound of Theorem~\ref{thm:main} uses neither the run count nor any
restriction on how the deletion set is chosen.


\begin{thebibliography}{99}
\raggedright

\bibitem{AF}
Shinwoo An and Arnold Filtser.
Directed Low Diameter Decomposition for Structured Digraphs.
In \emph{APPROX/RANDOM 2026}, article~16.
\href{https://doi.org/10.4230/LIPIcs.APPROX/RANDOM.2026.16}{doi:10.4230/LIPIcs.APPROX/RANDOM.2026.16}.
See the definitions and table in
\href{https://arxiv.org/abs/2606.31560}{arXiv:2606.31560}, PDF p.~2.

\bibitem{BCKM}
Krist\'of B\'erczi, Karthekeyan Chandrasekaran, Tam\'as Kir\'aly, and Vivek Madan.
A tight \(\sqrt{2}\)-approximation for Linear 3-Cut.
\emph{Mathematical Programming}, 184, 411--443, 2020.
Earlier version: \href{https://egres.elte.hu/tr/egres-17-10.pdf}{EGRES Technical Report 2017-10},
2017, PDF p.~5 for general linear cut.

\bibitem{BFHL}
Karl Bringmann, Nick Fischer, Bernhard Haeupler, and Rustam Latypov.
Near-Optimal Directed Low-Diameter Decompositions.
\href{https://arxiv.org/abs/2502.05687}{arXiv:2502.05687}, 2025,
PDF p.~3 for the strongly connected component guarantee.

\bibitem{CV}
Robert D.~Carr and Santosh Vempala.
Randomized metarounding.
\emph{Random Structures \& Algorithms}, 20(3), 343--352, 2002.
\href{https://doi.org/10.1002/rsa.10033}{doi:10.1002/rsa.10033}.

\bibitem{CJ}
Chandra Chekuri and Rhea Jain.
Node-Weighted Multicut in Planar Digraphs.
\href{https://arxiv.org/abs/2601.20038}{arXiv:2601.20038}, 2026,
pp.~3--4 for the layering argument and p.~4 for the equivalence
between gap and marginal bounds.

\bibitem{CKKV}
Chandra Chekuri, Sudeep Kamath, Sreeram Kannan, and Pramod Viswanath.
Delay-constrained Unicast and the Triangle-Cast Problem.
In \emph{IEEE International Symposium on Information Theory}
(ISIT 2015), pp.~804--808, Theorem~4.
\href{https://doi.org/10.1109/ISIT.2015.7282566}{doi:10.1109/ISIT.2015.7282566}.

\bibitem{CM}
Chandra Chekuri and Vivek Madan.
Approximating Multicut and the Demand Graph.
In \emph{Proceedings of the Twenty-Eighth Annual ACM-SIAM Symposium
on Discrete Algorithms} (SODA 2017), pp.~855--874.
\href{https://doi.org/10.1137/1.9781611974782.54}{doi:10.1137/1.9781611974782.54}.
See Question~1 in \href{https://arxiv.org/abs/1607.07200}{arXiv:1607.07200},
PDF p.~3.

\bibitem{CK06}
Julia Chuzhoy and Sanjeev Khanna.
Hardness of Cut Problems in Directed Graphs.
In \emph{Proceedings of the 38th Annual ACM Symposium on Theory of
Computing} (STOC 2006), pp.~527--536.

\bibitem{CK09}
Julia Chuzhoy and Sanjeev Khanna.
Polynomial Flow-Cut Gaps and Hardness of Directed Cut Problems.
\emph{Journal of the ACM}, 56(2), 2009.
The preliminary version appeared in \emph{Proceedings of the 39th Annual ACM Symposium on Theory of Computing} (STOC 2007), pp.~179--188.

\bibitem{EJTT}
Robert F.~Erbacher, Trent Jaeger, Nirupama Talele, and Jason Teutsch.
Directed Multicut with Linearly Ordered Terminals.
\href{https://arxiv.org/abs/1407.7498}{arXiv:1407.7498}, 2014.

\bibitem{KS}
Ken-ichi Kawarabayashi and Anastasios Sidiropoulos.
Embeddings of planar quasimetrics into directed \(\ell_1\) and
polylogarithmic approximation for directed sparsest-cut.
In \emph{Proceedings of the 62nd IEEE Annual Symposium on Foundations
of Computer Science} (FOCS 2021), pp.~480--491, Theorems~I.3--I.4.
\href{https://doi.org/10.1109/FOCS52979.2021.00055}{doi:10.1109/FOCS52979.2021.00055}.
See the overview in \href{https://arxiv.org/abs/2111.07974}{arXiv:2111.07974},
PDF p.~5.

\bibitem{LT}
Richard J.~Lipton and Robert Endre Tarjan.
A separator theorem for planar graphs.
\emph{SIAM Journal on Applied Mathematics}, 36(2), 177--189, 1979.

\bibitem{Lupini}
Martino Lupini.
Unbounded integrality gaps for skew multicut and directed linear cut.
Zenodo preprint, December 14, 2026, Theorem~1.1 and \S 2.
\href{https://doi.org/10.5281/zenodo.25157468}{doi:10.5281/zenodo.25157468}.

\bibitem{MSS}
Facundo M\'emoli, Anastasios Sidiropoulos, and Vijay Sridhar.
Quasimetric embeddings and their applications.
In \emph{Proceedings of the 43rd International Colloquium on Automata,
Languages, and Programming} (ICALP 2016).
\href{https://doi.org/10.4230/LIPIcs.ICALP.2016.85}{doi:10.4230/LIPIcs.ICALP.2016.85}.
Journal version in \emph{Algorithmica}, 80(12), 3803--3824, 2018.
Numbering follows \href{https://arxiv.org/abs/1608.01396}{arXiv:1608.01396},
\S 3, Theorem~8 and Algorithm~2.

\bibitem{SSZ}
M.~Saks, A.~Samorodnitsky, and L.~Zosin.
A lower bound on the integrality gap for minimum multicut in directed
networks. \emph{Combinatorica}, 24(3), 525--530, 2004.
\href{https://doi.org/10.1007/s00493-004-0031-x}{doi:10.1007/s00493-004-0031-x}.

\bibitem{SSS}
Ario Salmasi, Anastasios Sidiropoulos, and Vijay Sridhar.
On Constant Multi-Commodity Flow-Cut Gaps for Families of Directed Minor-Free Graphs.
In \emph{Proceedings of the Thirtieth Annual ACM-SIAM Symposium on
Discrete Algorithms} (SODA 2019), pp.~535--553.
\href{https://doi.org/10.1137/1.9781611975482.34}{doi:10.1137/1.9781611975482.34}.
The quasipartition theorems are numbered 1.5 and 1.6 in the full
version, \href{https://arxiv.org/abs/1711.01370}{arXiv:1711.01370}.

\bibitem{Sridhar}
Vijay Sridhar.
\emph{On the effect of asymmetry and dimension on computational geometric problems}.
PhD dissertation, Ohio State University, 2018, \S 6.1.
\href{https://rave.ohiolink.edu/etdc/view?acc_num=osu1531362300593304}{OhioLINK accession osu1531362300593304},
PDF p.~127.

\bibitem{Thorup}
Mikkel Thorup.
Compact oracles for reachability and approximate distances in planar digraphs.
\emph{Journal of the ACM}, 51(6), 993--1024, 2004.
\href{https://doi.org/10.1145/1039488.1039493}{doi:10.1145/1039488.1039493}.

\end{thebibliography}
\end{document}